\documentclass[11pt,reqno]{amsart}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[textwidth=5.76in,textheight=8.5in,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174B62}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfencoding=auto,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Four-leaf universality at martensitic grain boundaries},pdfauthor={123456}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\lam}{\mathrm{lam}}
\newcommand{\pc}{\mathrm{pc}}

\newcommand{\BTO}{\ensuremath{\mathrm{BaTiO}_3}}
\newcommand{\FePd}{\ensuremath{\mathrm{Fe}_{70}\mathrm{Pd}_{30}}}

\numberwithin{equation}{section}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{.5\linespacing\@plus.7\linespacing}{-.5em}{\normalfont\bfseries}}
\makeatother
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}

\title[Four-leaf universality]{Four-leaf universality at martensitic grain boundaries}
\author{123456}
\date{December 2026}
\begin{document}
\begin{abstract}
Two parent crystals undergoing the same cubic-to-tetragonal
transformation meet along a plane. For every boundary geometry and every
positive ratio of axial to basal stretch, we prove that a simple twin
in one grain can match a binary laminate of at most four leaves in the
other. At least one of the two assignments works, allowing zero
fractions. Prescribing the simple side in advance fails on open sets
at every non-unit stretch.

The mathematical track (Sections~\ref{sec:metric}--\ref{sec:suite})
follows intersection degree modulo two from the normalized affine
limit. The freedom to change one boundary sign at a time forces a
match, possibly on an edge. At least \(48\) of the \(288\) labelled
edge--sheet pairs work. Where the linearized problem loses rank,
a three-atom partner suffices. We also determine the limiting metric
sets at extreme strains and prove that every four-atom homogeneous
gradient Young measure generated by bounded gradients and visiting
all three wells is a balanced four-leaf laminate.

The applied track (Section~\ref{sec:guide}) is a standalone guide to
what this matching result implies for an isolated facet, a shared
state at a triple junction, and measurements with finite angular
resolution. It also explains why variant counts in a finite-time
micrograph cannot by themselves test stress-free compatibility.
\end{abstract}
\maketitle
\section{The question and a reader's guide}\label{sec:intro}

Two differently oriented parent crystals undergo the same
cubic-to-tetragonal transformation. Can their stress-free mixtures
meet along a prescribed plane? We allow a simple twin on one side
and a binary laminate with up to four leaves on the other. Even with
the plane and both orientations fixed, one choice remains. Which
grain carries the more intricate pattern?

In the three-variant model \cite{BG,BJ87}, each variant stretches one
cubic axis differently from the other two. A simple twin alternates two
compatible variants across parallel twin planes. For the construction
used here, two such colonies share a variant and are themselves
laminated together. This gives four leaves from three variants.
Other four-leaf trees can use just two variants. Throughout, a fraction
may vanish, so a simpler state is also admissible.

Theorem~\ref{thm:universal} shows that at least one assignment of the
two roles works at every positive stretch ratio \(t\) and every
geometry in \(\mathbb S^2\times\mathrm{SO}(3)\). The choice matters
for these budgets. At each \(t\ne1\) there is an open set on which
prescribing the simple side precludes a match. In particular, the
orientation ball excluded in Companion Paper~1 \cite{P1} for that
stretch is covered in the reverse order. The radius depends on \(t\).

\paragraph{From a support count to a boundary argument.}
Ball and Galanopoulou \cite[Section~3.4]{BG} asked whether a total of
five or more supporting matrices suffices for generic compatibility.
Paper~1 \cite{P1} disproved that general conjecture. Any three-atom
mixture uses at most two tetragonal wells, and even the full
polyconvex hull in the other grain cannot bridge the forbidden ball.
Four leaves introduce \(24\) triangular families of metrics, each
bounded by three simple-twin arcs. At the normalized unit-stretch
limit their projections become affine triangles with a common
relative-interior centroid. Paper~1 bounded the Haar probability of
any failure in both orders by \(O(|t-1|^2)\) near unit stretch.
This left open the possibility of failures near loss of rank or at
large finite strains.

We resolve the question by comparing the boundaries of the triangular
families. For a dense open set of frames, each signed pair of simple
edges meets at most once along the strain segment from the affine
limit. Each such contact is transverse, and opposite sign pairs
cannot both meet. The physical sheets realize all eight assignments
of the three boundary signs. Changing just one sign lets us compare
the degrees of two prisms modulo two. If the target has an edge
contact we already have a match. Otherwise the comparison forces odd
degree in at least one prism in one of the two orders. Compactness
retains a match in a closed prism at exceptional orientations.

\paragraph{Counting atoms and counting leaves.}
Can four supporting gradients realize a macroscopic state that no
four-leaf tree can reach? Two or three pairwise rank-one-incompatible
matrices support only Dirac homogeneous gradient Young measures
\cite{BJ87,BJ15,Sv92}. For four such matrices, exact Lipschitz
inclusions are still rigid on a connected domain \cite{CK02}.
Yet sequences of bounded gradients can generate an infinite cyclic
\(T_4\) laminate with four incompatible atoms \cite{BFJK94,Ta93}.
No finite splitting tree has those atoms as its leaves.

Paper~1 gave a two-well example whose mean is already attainable
with three leaves. We prove that if a homogeneous gradient Young
measure generated by bounded gradients on four distinct \(3\times3\)
matrices has no finite binary splitting on those atoms, its support
must fit in a translated \(2\times2\) block after changes of bases.
This necessary condition cannot hold for four distinct matrices
visiting all three tetragonal wells. It follows that \(E_4=E_4^{\lam}\),
with the stronger measure-level conclusion of Theorem~\ref{thm:atoms}
in the three-well case.

\paragraph{Two ways to read this paper.}
The mathematical track starts with the metric construction in
Section~\ref{sec:metric}. Section~\ref{sec:universal} proves the
matching theorem and counts successful labelled prisms.
Sections~\ref{sec:strata} and~\ref{sec:limits} treat loss of rank,
the axial obstruction and the two extreme strains.
Section~\ref{sec:atoms} proves four-atom closure and derives bounds
on the number of leaves needed at a triple junction.
Sections~\ref{sec:cover} and~\ref{sec:suite} describe the orientation
quotient, certified local windows and exact algebraic examples.

The applied track in Section~\ref{sec:guide} can be read independently.
It connects the choice of grain roles on an isolated facet \cite{P1}
to the constraints at a triple junction \cite{P2}, then considers what
can be tested with uncertain orientations or finite-time observations
\cite{P3}.

\section{The metric carried by a laminate}\label{sec:metric}

Let \(\eta_1>0\) be the basal stretch and \(\eta_2>0\) the axial
stretch, both measured relative to the parent lattice. Dividing all
gradients by \(\eta_1\) leaves a single ratio \(t=\eta_2/\eta_1\).
In the parent cubic axes \(e_1,e_2,e_3\) we write
\[
 U_i=I_3+(t-1)e_i e_i^\top,\quad
 K=\bigcup_{i=1}^3\mathrm{SO}(3)U_i,\quad
 h=t^2,\quad d=h-1,\quad \rho=\frac{d}{h+1}.
\]
Write \(E_r\) for the barycentres of homogeneous gradient Young measures
generated by uniformly bounded gradients \cite{KP91} and supported on
at most \(r\) matrices in \(K\). The subset \(E_r^{\lam}\) consists of
barycentres obtained by successive binary rank-one splittings
\cite{BJ87} with at most \(r\) terminal leaves. Both sets are invariant
under left multiplication by proper rotations. The polyconvex hull
\(K^{\pc}\) consists of barycentres of probability measures on \(K\)
whose cofactor and determinant averages equal the corresponding minors
of the barycentre. Weak continuity of minors gives \(E_r\subset K^{\pc}\).
Every \(F\in K^{\pc}\) satisfies \(\det F=t\), since this holds on \(K\).
At \(t=1\) all three wells reduce to \(\SO\) and the identity matches
across every interface. Except where indicated, we take \(t\ne1\).

\paragraph{Frames and matching.}
In coordinates of the first grain let \(m\in\mathbb S^2\) be the
interface normal and let \(R\in\mathrm{SO}(3)\) map first-grain
coordinates to second-grain coordinates. Take a \(3\times2\) orthonormal
tangent frame \(X\) with \(X_1\times X_2=m\), where \(X_a\) are columns.
Write \(Y=RX\). Equivalently \(X,Y\) are the first two columns of
two lab-to-crystal rotations with the interface normal along the third
laboratory axis. We use scalar-first quaternions \(q=(w,b)\), so
\(R(q)u=((w^2-|b|^2)u+2(b\cdot u)b+2w\,b\times u)/(w^2+|b|^2)\).
Put
\[
 v_i=X^\top e_i,\quad w_i=Y^\top e_i,\quad
 V_i=v_i v_i^\top,\quad W_i=w_i w_i^\top,\quad
 \sum_i V_i=\sum_i W_i=I_2 .
\]
For gradients \(A,B\) in their respective crystal frames,
\(A-QBR=b\otimes m\) for some \(Q\in\mathrm{SO}(3)\), \(b\in\mathbb R^3\)
if and only if
\[
 X^\top A^\top A X=Y^\top B^\top B Y.
\]
Indeed equality of the Gram matrices gives an isometry between the
two column pairs, extended to a proper rotation using the oriented
normals. The converse follows on multiplying by \(X\).
Write \(\mathcal C_{r,s}(t)\) for orientations \((m,R)\) permitting
this equality with \(A\in E_r,B\in E_s\), using \(4^{\lam}\) in an
index to impose the binary restriction. Grain exchange takes
\((m,R)\) to \((Rm,R^\top)\). Our metric coordinates for a crystal
with tangent frame \(X\) are
\(\mathcal F_X(C)=X^\top(C-I_3)X/d\), where \(C=A^\top A\).
For any column \(a\) put \(a^{\otimes2}=aa^\top\).

\paragraph{Simple edges.}
The two signed simple twins on \(\{i,j\}\), with fraction \(x\) in
variant \(j\), have normalized tangent metrics
\begin{equation}\label{eq:twin}
 \mathcal F_X(C_{ij}^\sigma(x))
 =(1-x)V_i+xV_j-\rho x(1-x)(v_i+\sigma v_j)^{\otimes2},
 \qquad \sigma=\pm1 .
\end{equation}
The full metric \(C_{ij}^\sigma\) is \(I_3\) plus \(d\) times the
right side with each \(v_a\) replaced by \(e_a\) and \(V_a\) by
\(e_a e_a^\top\). For example, the rotations aligning the two pure
stretches on \((e_i+\sigma e_j)^\perp\) exist by equality of the
restricted metrics. Interpolation of the gradients subtracts the
squared jump times \(x(1-x)\) from the interpolated metric. On that
plane the two images of \(e_i-\sigma e_j\) agree, and the projection
of the jump on \(e_i\) along this common image is
\((1-h)/\sqrt{1+h}\) up to sign. The perpendicular components agree
by equality of the planar determinants. Thus the jump has the form
\(a\otimes(e_i+\sigma e_j)\) with \(|a|^2=d^2/(1+h)\), giving
\eqref{eq:twin}. The squared Frobenius norm of the full jump is
\(2|a|^2\), since the chosen normal has squared length two.

\paragraph{Triangular fillings.}
We recall the four-leaf construction of \cite{P1} with parameters
chosen to keep the domain fixed through \(t=1\). Choose a shared
variant \(i\), list the remaining two as \(j,\ell\) in increasing order,
and choose \(\sigma,\tau=\pm1\). On the closed simplex
\(\Delta=\{p\in[0,1]^3:\sum p_a=1\}\) put
\[
 p_i=1-v,\qquad p_j=v-w,\qquad p_\ell=w,\qquad 0\le w\le v\le1 .
\]
The children are \(C_{ij}^\sigma(v)\) and \(C_{i\ell}^\tau(v)\).
Use the vectors and positive denominators
\begin{align*}
 n&=e_j-\sigma\tau e_\ell,\qquad
 L=\sigma\rho(1-v)e_i-\tfrac12[1-\rho(1-v)](e_j+\sigma\tau e_\ell),\\
 D_1&=(dv-h)^2+h(2+h),\qquad D_2=(dv+1)^2+1+2h .
\end{align*}
Define the symmetric correction matrices
\[
 H_1=\rho\,\frac{d^2(v^2-2v)+2(1+h^2)}{D_1}\,nn^\top,
 \qquad H_2=\frac{4d(1+h)}{D_2}\,LL^\top .
\]
For \(r=1,2\) the two fillings are
\begin{equation}\label{eq:sheet}
 \frac{C_{4,r}(v,w)-I_3}{d}
 =\frac{C_{ij}^\sigma(v)-I_3}{d}
    +w(nL^\top+Ln^\top)-w(v-w)H_r .
\end{equation}
The first term on the right uses the polynomial expression following
\eqref{eq:twin}. The tangent version of \eqref{eq:sheet} is obtained
by compression with \(X\) or \(Y\).

For clarity, the difference of the two child metrics, second minus
first, is \(dv(nL^\top+Ln^\top)\). Its two planes of vanishing
restriction are \(n^\perp,L^\perp\) when \(v>0\).
Aligning the child gradients on one of the planes gives a rank-one
jump \(a\otimes N\), where \((N,P)=(n,L)\) or \((L,n)\).
Writing \(F^\top F=C=C_{ij}^\sigma(v)\) for the first child, we have
\[
 F^\top a=dvP-\tfrac12|a|^2N,\qquad
 N^\top C^{-1}F^\top a=0 .
\]
The first identity compares metrics and the second compares
determinants. Substitution gives
\(
 |a|^2=2dv\,N^\top C^{-1}P/(N^\top C^{-1}N)
\)
and hence \(|a|^2 NN^\top=d v^2H_r\). Mixing at fraction \(w/v\)
now gives \eqref{eq:sheet}, including the apex by continuity.
Both expressions are smooth on the fixed closed triangle for
\(0<h<\infty\) and reduce after normalization at \(h=1\) to
\(\diag(p)\).

\begin{lemma}[Independent boundary signs]\label{lem:signs}
The sheet with shared variant \(i\) has signs \(\sigma,\tau\)
on \(ij,i\ell\) and respectively \(-\sigma\tau,+\sigma\tau\) on
\(j\ell\) for \(r=1,2\). Every assignment of the three edge signs
has three labelled fillings.
\end{lemma}
\begin{proof}
Set \(w=0,w=v,v=1\) in turn. At \(v=1\), \(H_1=\rho nn^\top\)
and \(H_2=\rho(e_j+\sigma\tau e_\ell)^{\otimes2}\).
Thus the third sign can be set independently. Each choice of \(i\)
gives one filling with the prescribed signs.
\end{proof}

\paragraph{The glued parameter space.}
There are three pure vertices and six signed edges. Attach the
\(24\) triangles by the preceding lemma. One may also fill each
two-edge loop on the same variant pair by its two-well disk. Its
inactive axis is fixed and its active block \(S\) satisfies
\begin{equation}\label{eq:diamond}
 S>0,\qquad \det S=h,\qquad \tr S+2|S_{12}|\le1+h .
\end{equation}
Indeed in coordinates \((S_{11}-S_{22},S_{12})=(D,z)\), the trace
is \(\sqrt{4h+D^2+4z^2}\), so the disk is
\(D^2+4(1+h)|z|\le d^2\) with boundary \eqref{eq:twin}.
Paper~1 identifies these three disks and the triangular fillings as
the complete four-leaf metric family. Each signed edge has twelve
triangular incidences and one disk incidence. This description is an
abstract complex with a continuous metric map. Different cells need
not have disjoint images, especially after projection.
The global existence proof uses only the triangular cells.

\section{A parity argument for arbitrary finite strain}\label{sec:universal}

Fix a simple-twin edge on one side and a triangular four-leaf sheet
on the other. Their parameters form a prism \([0,1]\times\Delta\).
As the strain varies, the degree of the metric difference modulo two
is constant as long as the prism boundary stays free of zeros. At a
regular value this degree counts interior solutions modulo two.
The degree remains meaningful when solutions merge or cease to be
isolated.

The two triangular ends of the prism correspond to pure variants
on the simple side. For generic frames these ends carry no zeros
along the homotopy. The three lateral faces record meetings of two
simple twins. By Lemma~\ref{lem:signs}, changing the filling can
reverse the twin sign on exactly one lateral face while leaving the
other two faces and the initial affine map unchanged. This lets us
compare degrees without following individual roots.

\begin{theorem}[Either-order universality]\label{thm:universal}
At every \(0<t<\infty\) and every geometry in
\(\mathbb S^2\times\SO\), some assignment of the grains admits a match
between a simple twin and one of the \(24\) triangular four-leaf
sheets. Fractions on the boundary of the prism are allowed.
In particular,
\[
 \mathcal C_{2,4^{\mathrm{lam}}}(t)\cup
 \mathcal C_{4^{\mathrm{lam}},2}(t)
       =\mathbb S^2\times\mathrm{SO}(3).
\]
The assertion about triangular sheets dispenses with the three
additional two-well determinant hulls in \(E_4^{\lam}\).
\end{theorem}

\subsection{The initial and lateral faces}
Fix \(t\ne 1\). Use the normalized tangential metrics of
\eqref{eq:twin} and \eqref{eq:sheet}, varying the strain parameter
\(\lambda\) along the segment from \(0\) to
\(\rho=(t^2-1)/(t^2+1)\). At \(\lambda\ne0\) the squared stretch ratio
is \((1+\lambda)/(1-\lambda)\). At zero we use the continuous affine
limit. In particular the same triangle of barycentric coordinates
\(\Delta\) works for the entire path.

Write \(V_i=v_iv_i^\top\) and \(W_j=w_jw_j^\top\) for the two projected
triples. We first work on the following open dense set.
\begin{enumerate}
\item Every pair among the six vectors \(v_i,w_j\) is linearly independent.
\item For every pair of edges \(\{i,j\},\{k,l\}\), the three matrices
\begin{equation}\label{eq:skewedges}
  V_j-V_i,\qquad W_l-W_k,\qquad V_i-W_k
\end{equation}
are linearly independent in \(\operatorname{Sym}_2\).
\end{enumerate}
These are finitely many strict algebraic conditions on two oriented frames.
They are proper, as one may check simultaneously using the scalar-first
quaternions \((1,2,3,4)\), \((2,5,7,11)\) for the lab-to-crystal
rotations (the exact determinants are checked in the supplement).
Real analyticity on the connected frame space gives density. Orthogonal
basis changes on the tangent plane preserve both conditions, so this
argument descends to the physical orientations.

A pure state on either side cannot match the other sheet anywhere along
this strain path. Indeed the normalized pure state vanishes as a quadratic
form on a unit direction perpendicular to its projected axis. Each projected
axis of the opposite grain has nonzero component along that direction.
For \(\lambda=0\) every convex combination of the opposite pure states
therefore has strictly positive value there. For \(\lambda\ne0\), the same
conclusion follows from the polyconvex estimate in \cite{P1}. To recall
the argument, let \(C\) be the full metric of the opposite laminate, \(u\)
the corresponding unit direction in its crystal coordinates,
\(h=(1+\lambda)/(1-\lambda)\), and \(a\) the average of \(u_j^2\) with
the variant weights. Jensen's inequality for gradients and cofactors gives
\[
 u^\top C u\le 1+(h-1)a,\qquad
 u^\top h C^{-1}u\le h-(h-1)a .
\]
Here \(a>0\). For \(h<1\) the first inequality gives \(u^\top C u<1\).
For \(h>1\) the product of the two left sides is at least \(h\), so
\(u^\top C u>1\). Division of the difference by \(h-1\) gives strict
positivity in both cases.

At \(\lambda=0\) the difference of the two affine triangles vanishes at
their common centroid. Its differential on the product of their affine
spans in parameter space has rank three. Indeed the columns in
\eqref{eq:skewedges} belong to its range, since the centroids coincide.
Thus the zero set in \(\Delta\times\Delta\) is a nontrivial closed segment.
Neither endpoint can involve a pure state or two simultaneous edges, the
latter by \eqref{eq:skewedges}. Each endpoint consequently belongs to the
relative interior of a single prism, either edge times triangle or triangle
times edge. The initial affine difference on that prism has one regular
zero, since the line through the interior centroid crosses its supporting
hyperplane transversely.

\subsection{One crossing at most and opposite sign pairs}
For a fixed pair of edges and signs \(\sigma,\tau\in\{-1,1\}\), put
\[
 \begin{aligned}
  P&=(v_i+\sigma v_j)(v_i+\sigma v_j)^\top,
  &Q&=(w_k+\tau w_l)(w_k+\tau w_l)^\top,\\
  M&=\det[v_i,v_j]^2,&N&=\det[w_k,w_l]^2.
 \end{aligned}
\]
Both \(M,N\) are positive. If the fractions on these edges are \(x,y\),
write \(p=x(1-x)\), \(q=y(1-y)\). A crossing means a zero of
\begin{equation}\label{eq:crossing}
 G=V_i+x(V_j-V_i)-\lambda p P
      -W_k-y(W_l-W_k)+\lambda q Q.
\end{equation}
By the preceding arguments \(0<x,y<1\) and \(\lambda\ne0\).

\begin{lemma}\label{lem:crossing}
For fixed edges and signs there is at most one crossing on the strain
segment, and any crossing is a regular zero in \((x,y,\lambda)\).
For fixed edges, sign pairs \((\sigma,\tau)\) and
\((-\sigma,-\tau)\) cannot both give crossings on that segment.
\end{lemma}
\begin{proof}
Taking determinants of the two edge metrics gives respectively
\((1-\lambda)pM\) and \((1-\lambda)qN\). Equality forces
\(pM=qN\). Substituting this relation in \eqref{eq:crossing} leaves a
linear system in \(x,y,u=\lambda p\) with third column
\(-P+(M/N)Q\). At a solution that column cannot be in the span of the
two edge directions by \eqref{eq:skewedges}. Thus \(x,y,u\), and hence
\(\lambda\), are unique. For regularity, an infinitesimal variation
annihilating \(dG\) also annihilates the differential of the determinant
difference, since the two matrices agree there. As \(1-\lambda>0\), it
annihilates \(d(pM-qN)\). The same invertible linear system now forces
\(dx=dy=du=0\), whence \(d\lambda=0\).

Choose a symmetric matrix \(S\) orthogonal to both edge directions in
the Frobenius pairing. Scale its sign so that
\[
 \alpha=S:V_i=S:V_j,\quad
 \beta=S:W_k=S:W_l,\quad H=\alpha-\beta>0 .
\]
This is possible by \eqref{eq:skewedges}. Define
\(C_*=v_i^\top S v_j\), \(D_*=w_k^\top S w_l\), and \(K_*=\det S\).
The two Gram determinants give
\[
 \alpha^2-C_*^2=MK_*,\qquad \beta^2-D_*^2=NK_* .
\]
Pairing \eqref{eq:crossing} with \(S\) at a crossing yields
\begin{equation}\label{eq:signsupport}
 H=2\lambda pM(L_\sigma-R_\tau),\qquad
 L_\sigma=\frac{\alpha+\sigma C_*}{M},\qquad
 R_\tau=\frac{\beta+\tau D_*}{N}.
\end{equation}
The sign of \(\lambda\) is constant on the punctured segment.
Since \(pM=qN\le\min(M,N)/4\) and \(|\lambda|<1\), each crossing requires
\[
 \operatorname{sgn}(\rho)(L_\sigma-R_\tau)
                    > \frac{2H}{\min(M,N)} .
\]
But the two Gram identities give
\begin{equation}\label{eq:oppsigns}
 \begin{aligned}
 (L_\sigma-R_\tau)(L_{-\sigma}-R_{-\tau})
    &=\frac{H^2-(\sigma C_*-\tau D_*)^2}{MN}\\
    &\le\frac{H^2}{MN}.
 \end{aligned}
\end{equation}
Crossings for both pairs would give a product above
\(4H^2/\min(M,N)^2\). The contradiction applies for either sign
of the strain and every signature of \(S\).
\end{proof}

\subsection{Closing the parity argument}
\begin{proof}[Proof of Theorem~\ref{thm:universal}]
Suppose there is no match at the target strain in either order.
Fix one signed edge of grain \(A\) and a sheet of grain \(B\), and
consider the normalized difference on the four-dimensional polytope
\[
 [0,1]\times\Delta\times[0,1],\qquad \lambda=s\rho,\quad 0\le s\le1,
\]
with \(s\) its last coordinate. Its restriction to the boundary is a
continuous map from a three-sphere to \(\mathbb R^3\). The total number
of boundary zeros is even. Indeed the map considered in the one-point
compactification of \(\mathbb R^3\) misses infinity, so has degree zero
modulo two. Every zero is in an open three-face and is regular there by
the initial-face argument and Lemma~\ref{lem:crossing}. Thus every local
degree is one modulo two. This uses no regularity of the interior zeros.

Let \(b_{e,\sigma}\) be the initial count for this prism and
\(c_{ef}(\sigma,\tau)\in\{0,1\}\) the crossing count for its signed edge
\(e\) against signed edge \(f\) on the other grain. There are no final
zeros by hypothesis and no pure matches. Consequently,
\[
 b_{e,\sigma}+\sum_{f} c_{ef}(\sigma,\tau_f)
                       \equiv0\pmod 2 .
\]
Every triple of signs \((\tau_f)_f\) occurs on a physical sheet, with
the same initial affine map. Comparing two triples differing only at
\(f\) proves that \(c_{ef}(\sigma,\tau)\) is independent of \(\tau\).
The prism with the grains exchanged shows independence of \(\sigma\).
All four entries therefore agree. Lemma~\ref{lem:crossing} makes one of
them zero, so all vanish. This would force all initial counts to be even
in both orders, contradicting the initial transverse endpoint.

Finally, for any fixed finite \(t\ne1\), the two assignments together
give a finite union of closed incidence conditions projected from compact
parameter domains. The resulting closed orientation set contains the
dense set treated above, hence contains every orientation. At \(t=1\)
the identity metric suffices.
\end{proof}

\begin{remark}
The comparison uses both assignments even if the eventual witness works
in just one. If one assignment is prescribed, the counts need only be
constant along the rows of a sign table. The column comparison is then
unavailable. Likewise the proof follows a parity through strain, without
claiming a continuous choice of a laminate through changes of orientation.
\end{remark}

\subsection{How many labelled choices survive?}

A \emph{source} specifies the grain that carries the simple twin and
one of its six signed edges. Each of the \(12\) sources pairs with
\(24\) sheets on the opposite grain. We count one \emph{incidence}
whenever the corresponding closed prism contains a match, regardless
of how many solutions it contains.

\begin{corollary}\label{cor:48}
At every positive stretch ratio and every orientation at least \(48\)
of the \(288\) labelled prisms contain a match, involving at least
three distinct signed sources. Different labels can represent the
same physical gradients or volume fractions on a boundary.
\end{corollary}
\begin{proof}
Work first on the dense set above and take the target away from
edge contacts. For each prism the degree of its final map modulo two is
the sum of the initial and lateral counts modulo two. Indeed the final
boundary is free of zeros. One can count a nearby regular value on all
faces of the four-dimensional polytope, using the same even-degree
argument as before. The regular initial and lateral counts persist
and no zero can appear near the face boundaries. This also proves the
degree formula when final interior roots are singular.

Each signed source starts with a bit \(b\) independent of partner
signs. Precisely two distinct unsigned sources have \(b=1\), from
the two ends of the initial segment. They are distinct since a line
through the interior cannot meet the same supporting plane twice.
Thus four signed sources start at one. For each signed source its
final degree is an affine function over \(\mathbb F_2\) of the three
partner signs coded as bits. Each incident square of crossing counts
contributes one row or one column, evaluated at the relevant sign.
A nonconstant row or column makes the degree nonconstant, since
different squares use different variables. Assign weights \(0,1,2\)
to sources with degree identically zero, nonconstant, or identically
one. A unit of weight guarantees \(12\) incidences by
Lemma~\ref{lem:signs}. A source of positive weight will be called
active in this proof.

By Lemma~\ref{lem:crossing} a nonempty square is a single entry, a
full row or a full column. If a source starts at one and ends with
weight zero, it needs a full row in its own ordering. This forces
both signs of the opposite edge to have weight one. In particular
there are at least three active sources. Indeed if no initial source
is lost there are four. Otherwise, if only the forced pair survived,
every initially positive source on the opposite grain would have to
belong to that pair, since a loss there forces two active sources
back on the first grain. At least one initially positive edge must
then lie on the first grain. Erasing both its signs would require
full rows against two different partner edges, forcing four active
sources.

It remains to rule out three active sources all of weight one.
Choose the grain with at most one active source and call it \(A\).
No initially positive source of \(B\) can be lost, since that
would activate two signs of \(A\). Both initial edges cannot belong
to \(B\), and if both belong to \(A\) at least one loses both signs,
forcing four active sources on \(B\). Hence there is one initial edge
on each side. The initial edge of \(A\) loses exactly one sign to
a full row against the initial edge of \(B\). Its surviving sign
must vary, so needs a different square with a nonconstant row.
A single occupied entry there activates a new source of \(B\),
while a full column reactivates the lost sign of \(A\). Both
are impossible. This proves the total weight is at least four.

For each generic orientation there are only finitely many
edge-contact strains, so the target can be approximated by strains
avoiding them. One can then approximate any orientation. Existence
for each fixed label is closed at positive finite stretch, and passage to
a subsequence with fixed successful labels preserves both bounds.
\end{proof}

\paragraph{An exact sign change.}
For example take the two matrices
\[
 X_0=\begin{pmatrix}-1&-1\\1&-1\\0&2\end{pmatrix},\qquad
 Y_0=\frac1{455}\begin{pmatrix}-424&302\\195&-845\\443&661\end{pmatrix}.
\]
Their common Gram matrix is \(\diag(2,6)\). One can use the columns
as given since the same congruence on both metrics preserves equality.
For \(t=6/5\) the unique lateral contact over all edge pairs occurs
between \(12\) and \(13\) with \((\sigma,\tau)=(-,+)\) at
\[
 x=y=43/107,\qquad \lambda=107/1032<11/61=\rho .
\]
The exact determinant of the derivative of \(G\) in upper triangular
entry order \((11,12,22)\) is \(-383616/126581\) in these coordinates.
Figure~\ref{fig:parity} illustrates how a single event changes the
answer for only part of the family.

\begin{figure}[tb]
\centering\includegraphics[width=\linewidth]{figures/parity.pdf}
\caption{A signed contact on the path to \(t=6/5\). The two rows
and two columns code the two twin systems on each edge. In the
highlighted row the lateral contribution changes by one when the
partner sign flips. All other contributions to that prism's parity
stay fixed.}\label{fig:parity}
\end{figure}

The independent enumeration in \texttt{verify\_core.py} starts with
the twelve weights \(2b\) and processes nine edge pairs. At each pair
it tries the nine possible squares. An unequal pair of bits sets
the corresponding weight to one. A constant one interchanges zero
and two, leaving one unchanged. A constant zero does nothing.
Identical weight vectors can be merged after each step because future
variables have not occurred. For each initial type this reduces
\(9^9=387{,}420{,}489\) abstract arrays to \(52{,}162\) final vectors.
The minimum weight sum is four in both cases. The minimum number of
active sources is four for both initial edges on one grain and three
for split initial edges. The enumeration allows arbitrary combinations
obeying the opposite-entry restriction. It does not prove geometric
attainment of the minima.

\section{What happens at loss of rank}\label{sec:strata}

Compactness already gives a match at singular orientations. Loss of
rank gives something stronger. Each projected pure-variant tensor is
positive semidefinite of rank at most one, and the common centroid
\(I_2/3\) lies in the relative interior of each hull. When a common
plane has a normal of nonzero trace, its conic section precludes
proper nesting. In the traceless case the vertices lie on two rays
and nesting can occur. In both cases the partner of a simple twin
needs at most three atoms at every finite strain.

\subsection{Conics and rays}
Put \(\Delta_A=\operatorname{conv}\{V_i\}\),
\(\Delta_B=\operatorname{conv}\{W_j\}\) and identify the space of
symmetric two by two matrices with Euclidean three-space using the
Frobenius pairing. Define
\[
 A_*=[V_1-V_3,\ V_2-V_3,\ -(W_1-W_3),\ -(W_2-W_3)] .
\]
Here and below a vertex can have more than one label.
Since both centroids are \(I_2/3\), rank below three is equivalent to
a common plane
\begin{equation}\label{eq:planar}
 S:V_i=S:W_j=c,\qquad S\ne0,\qquad c=\tr S/3 .
\end{equation}
The following classification includes the cases where the plane is
not unique.

\begin{proposition}\label{prop:strata}
Each triangle has dimension two except for a normal of type
\([110]\) up to signed permutation, where it is a segment.
For rank two the common plane is unique and for rank one both segments
coincide. Rank zero is impossible. Given a common plane, the following
alternatives exhaust its vertex triples.
\begin{enumerate}
\item If \(c\ne0\), change sign to take \(c>0\). The section of the
positive semidefinite cone has a strictly convex boundary, an ellipse,
a parabola or one branch of a hyperbola according as \(\det S\) is
positive, zero or negative. No vertex can lie in the other triangle
unless it is a vertex of both. If the two lists share a vertex
they coincide as multisets or \(S\) has eigenvalues \(2c,c\). In
this last case both triples contain the same forced vertex and their
remaining pairs are diameters.
\item If \(c=0\), in suitable tangent axes the section is the quadrant
of nonnegative diagonal matrices. Each triple is, up to exchange of
axes, \((a,0),(1-a,0),(0,1)\) with \(1/2\le a\le1\).
The value \(a=1\) gives an axial normal and \(a=1/2\) a collapsed
triangle.
\end{enumerate}
In every case without a shared vertex there is a transverse intersection
of two open edges, each generated by two independent projected axes.
\end{proposition}

\begin{proof}
The three projected rows span the tangent plane. Their tensors have
rank at most one and sum to \(I_2\). If they are collinear as points,
their line goes through a positive definite matrix, so at most two
distinct points on it have zero determinant. A repeated tensor has
twice its value plus the third tensor equal to \(I_2\). Thus it is
one half of an orthogonal projector of rank one, and the remaining
tensor is the complementary projector. Equivalently the squared
normal coordinates are \(1/2,1/2,0\) up to permutation, since
\(|v_i|^2=1-m_i^2\) and \(\det[v_i,v_j]^2=m_k^2\) for the remaining
index \(k\). The converse follows from the same identities.
Two parallel segment lines through the centroid coincide, giving
identical endpoints and multiplicities. These observations also give
the stated rank alternatives.

For \(c>0\) no two distinct vertices of the section can lie on the
same cone ray. Every open chord between them is positive definite.
Diagonalizing \(S\) in the equation \(S:M=c\), \(\det M=0\) gives
the three indicated conics. In the indefinite case only the positive
semidefinite branch belongs to the section. Strict extremality of
every boundary point forbids strict nesting. If one vertex is shared,
the remaining two on each side have the same midpoint by the sum
rule. To see the only possible ambiguity, write the chord as
\(M\pm D\). Its direction in the section must annihilate the
differential of the determinant at \(M\), since the endpoint
determinants agree. Unless this differential vanishes on the section,
the line, hence the unordered pair, is unique. A midpoint on the
boundary gives a repeated point by extremality. At an interior stationary
point \(M\), \(\operatorname{adj}M\) is proportional to \(S\), so \(S\)
is positive definite and \(M=cS^{-1}/2\). The remaining
vertex \(I_2-cS^{-1}\) is singular, giving the spectrum \(2c,c\).
Conversely, in its eigenbasis the row components \((x_i,y_i)\)
obey \(2x_i^2+y_i^2=1\). To see the forced vertex directly,
\(T=XSX^\top-cI_3\) has zero diagonal and determinant zero.
Thus \(2T_{12}T_{13}T_{23}=0\). Two projected rows are
\(S\)-orthogonal of squared \(S\)-length \(c\), so their tensors sum
to \(cS^{-1}\). This gives the same third point in both grains.

For \(c=0\) the two null lines of the traceless form are perpendicular.
The sum rule along them gives the asserted quadrant description,
including a possible zero row. If the apices on the unit axes agree,
a vertex is shared and strict nesting is possible. For example,
with apex \((0,1)\) the base interval \([9/25,16/25]\) lies strictly
inside \([25/169,144/169]\) on the horizontal axis. Otherwise,
in the absence of a shared vertex,
the two apices are on opposite axes and each base lies strictly
between the origin and the other apex. An edge joining \((a,0)\)
to \((0,1)\) crosses the edge joining \((0,b)\) to \((1,0)\) in both
interiors for \(0<a,b<1\).

Finally, in the nonzero-trace case the intersection contains the
centroid in the relative interiors of both triangles. For two ordinary
triangles without common vertices the intersection polygon can have
only edge crossings as vertices. Overlapping collinear chords would
have identical endpoints. For a segment and a triangle take an endpoint
of their intersection, and for two different segment lines take the
centroid. All such crossings are transverse. Distinct conic points give
independent generating rows.
\end{proof}

A common projected vertex already gives a pure match at every stretch.
Coincident multisets mean precisely that the two tangent frames agree
after a signed permutation of rows, since each tensor fixes its row
up to sign. This includes the trivial relative spin modulo a half-turn
and any stabilizers on crystal symmetry walls. A tangent to the smooth
conic cannot contain a second distinct point of the section. Contacts
at a shared vertex, repeated labels and common chords therefore require
no extra crossing argument. In particular the proper edge crossings
lie \emph{inside} the conic section.

\begin{figure}[tb]
\centering\includegraphics[width=\linewidth]{figures/conics.pdf}
\caption{Rank loss in the common metric plane. Each pair has a common
centroid (dot). Left, two inscribed triangles with transverse chord
crossings. Middle, a common vertex and two diameters. Right, the
trace-zero case with the unit apices on opposite rays.}\label{fig:conics}
\end{figure}

\subsection{A stronger theorem on the entire exceptional set}
\begin{theorem}\label{thm:rank23}
If \(\rank A_*<3\), then for every positive stretch ratio
\[
 (m,R)\in\mathcal C_{2,3}(t)\cup\mathcal C_{3,2}(t).
\]
At a proper crossing choose as the simple side the edge whose two
projected rows have the larger absolute determinant, breaking ties
arbitrarily. Either sign on this edge works.
\end{theorem}
\begin{proof}
We may take \(t\ne1\). Shared vertices were dealt with above.
Write \(U=[v_i,v_j]\), \(B=[w_k,w_l]\) for the two edge matrices
after the indicated exchange, and put
\[
 [a,b]=B^{-1}U,\quad D=\det[a,b]^2\ge1,\quad
 B^\top S B=\begin{pmatrix}c&g\\g&c\end{pmatrix},\quad
 \beta=v_i^\top S v_j .
\]
Taking determinants gives \(\beta^2=Dg^2-(D-1)c^2\).
If \(g=0\), then \(c\ne0,D=1,\beta=0\). Both pairs sum to
\(cS^{-1}\) in tensor coordinates, giving the same third vertex.
For a proper crossing in this case the two chords are diameters.
The center is a mixture of equal fractions on both. For either
simple sign at \(x=1/2\), \([a,b]\) is orthogonal, so the rotated
active block has the same eigenvalues as the simple twin block.
Its off-diagonal modulus need not decrease under general rotations,
but at equal fractions the simple block has equal diagonals and
therefore already maximizes that modulus. Thus \eqref{eq:diamond}
holds.

Suppose \(g\ne0\). For \(p=x(1-x)\) put
\[
 M=(1-x)aa^\top+xbb^\top-\rho p(a+\sigma b)^{\otimes2}.
\]
The required second active metric is \(I_2+dM\).
Since \(\det M=(1-\rho)pD\), the determinant equation reduces to
\begin{equation}\label{eq:crossq}
 F(x)=\tr M+2\rho pD-1=0 .
\end{equation}
Its endpoint signs are opposite. Indeed at \(\rho=0\) the affine
chord crosses the diagonal partner chord transversely. On the common
plane \(c(\tr M-1)=-2gM_{12}\) there, so for \(c\ne0\) the trace
crosses one strictly. For \(c=0\) the plane itself is diagonal in
these coordinates and the partner line is exactly the trace-one
line. In either case the endpoint values are strain independent.
This polynomial of degree at most two has exactly one interior root,
simple and continuous in \(-1<\rho<1\). Along it the block \(I_2+dM\)
is positive definite by continuation from the identity at zero with
determinant \(h>0\).

Pairing \(M\) with \(B^\top S B\) at the root gives
\[
 g M_{12}=-\rho p\,[c+\sigma\beta-cD].
\]
The needed bound \(|M_{12}|\le|\rho|pD\) holds for both signs. In
fact \(D|g|\ge(D-1)|c|\) by \(\beta^2\ge0\), and
\begin{equation}\label{eq:slack}
 [D|g|-(D-1)|c|]^2-\beta^2
       =D(D-1)(|g|-|c|)^2\ge0 .
\end{equation}
Substituting the trace equation shows this is exactly sufficient for
\eqref{eq:diamond}. Every block in that disk is available with three
leaves \cite{P1}. The simple twin and the disk point have equal
tangential metrics by construction.
\end{proof}

For \(D>1\), \(|c|\ne|g|\) and \(g\ne0\), the diamond slack is
strict, so the same ordered match persists on an open neighborhood
at fixed \(t\ne1\). A quantitative test is to bracket the simple root
by two rational fractions with opposite signs and verify the strict
diamond and positive trace inequalities on that whole interval.
All three tests survive any input box on which these inequalities
still hold by outward bounds. This gives existence separately for
each input, with fractions allowed to vary.

\begin{proposition}[Parabolic section]\label{prop:parabolic}
If \(\det S=0\) in \eqref{eq:planar}, a simple twin suffices on
\emph{both} sides at every finite stretch.
\end{proposition}
\begin{proof}
Take \(t\ne1\), since unit stretch is immediate. Choose tangent axes along and perpendicular to the range of \(S\).
Sign the projected rows to make their first coordinates \(1/\sqrt3\),
writing their second coordinates as \(b_i\). For the sign \(-1\)
on every edge, the normalized first diagonal entry is \(1/3\).
Writing the mixed entry as \(z/\sqrt3\), the second diagonal entry
on edge \(ij\) is
\[
 z^2+(1-\rho)(z-b_i)(b_j-z),\qquad z=(1-x)b_i+xb_j.
\]
Thus the map \((z,y)\mapsto(z,z^2+(1-\rho)(y-z^2))\) sends both
affine boundary curves to their simple-twin curves. Their common
point from Proposition~\ref{prop:strata} maps to a match.
\end{proof}

\subsection{Curvature and the normal rescaling}
Write \(T_{ab}=v_a^\top S v_b\) here for the entries of \(XSX^\top\).
A useful check on the singularities of \eqref{eq:planar} is
\[
 2T_{12}T_{13}T_{23}=\det(XSX^\top-cI_3)=-c(\det S-2c^2).
\]
For unit Frobenius norm and \(\tr S=\sqrt2\,u\) the right side is
\(u(9-10u^2)/(27\sqrt2)\). An infinitesimal rotation of two crystal
rows changes the diagonal by a multiple of
\(T_{ab}(e_a-e_b)\). The differential of the diagonal map under all row rotations loses rank on the trace plane
precisely when the graph of nonzero off-diagonals is disconnected,
so a vanishing determinant alone does not diagnose an isolated row.

Let \(s_{ab}\) denote the three boundary signs of a labelled sheet.
Expanding \eqref{eq:sheet} gives
\begin{equation}\label{eq:curv}
 C_4=I_3+d\diag(p)+d^2 Q_s(p)+O(d^3),\quad
 \begin{cases}
 (Q_s)_{aa}=-p_a(1-p_a)/2,\\
 (Q_s)_{ab}=-s_{ab}p_ap_b/2,\quad a\ne b .
 \end{cases}
\end{equation}
Indeed \(\rho=d/2+O(d^2)\). To order \(d\) in the normalized
metric the two outer corrections are \(d/2\) times the squares of
\(e_j-\sigma\tau e_\ell\) and \(e_j+\sigma\tau e_\ell\), respectively.
Combining with the first two terms of \eqref{eq:sheet} gives the
entries displayed above. The denominators remain strictly positive
on the compact parameter triangles near \(h=1\), so the error is
uniform with its first derivatives. The normal curvature is
\[
 S:X^\top Q_s(p)X=
 -\frac{c}{2}(1-|p|^2)-\sum_{a<b}s_{ab}T_{ab}p_ap_b .
\]
The diagonal contribution alone is the average over sign triples.

More explicitly, take differentiable frame paths \(X(d),Y(d)\)
through \eqref{eq:planar} with the derivative denoted by a dot at
zero. On any pair of sheets with signs \(s,r\), set
\(L(p,q)=\sum p_i V_i-\sum q_j W_j\) at zero. Write
\(L_0(\xi,\zeta)=\sum \xi_i V_i-\sum\zeta_j W_j\) for its differential
on the zero-sum subspaces. At a limiting match \(L(p,q)=0\), use
fractions \(p+d\xi,q+d\zeta\) in the closed triangles. For bounded
increments, which may depend on \(d\), the difference of the two
normalized tangent maps divided once more by \(d\) is
\begin{align*}
 &L_0(\xi,\zeta)+\sum_i p_i\dot V_i-\sum_j q_j\dot W_j\\
 &\hspace{22mm}{}+ X^\top Q_s(p) X-Y^\top Q_r(q)Y+o(1) .
\end{align*}
Thus pairing with \(S\) removes the adjustable first term and leaves
a linear tilt and a difference of signed quadratics. For rank one
one must pair with both independent annihilators. The same expansion
on a common edge is independent of the chosen incident filling.
At a tie one cannot infer persistence from the sign average. The
global comparison in Section~\ref{sec:universal} avoids any such
nondegeneracy requirement, even for approaches without bounded
rescaled increments.

\section{Directionality and extreme strains}\label{sec:limits}

\subsection{An axial grain can always take the compound role}

On an axial face the first grain can always take the four-leaf role,
whatever the relative rotation. Away from the axis, a related result
controls both the face normal and the rotation. For each non-unit
stretch the exclusion estimate of Paper~1 \cite{P1} gives a joint
neighborhood where only the reverse assignment can work. Its radius
depends on the stretch and the central rotation.

\begin{corollary}\label{cor:axial}
For \(m=e_3\) and \emph{every} \(R\in\mathrm{SO}(3)\), the ordered
pair \((E_4^{\lam},E_2)\) works for every \(t>0\). More generally let
\(R_*\) have \(\gamma=\min_{i,k}|(R_*)_{ik}|>0\) and let \(t\ne1\).
Throughout the open ball
\begin{equation}\label{eq:ball}
 \max\{|m-e_3|,\|R-R_*\|_F\}<\delta,\qquad
 \delta=\tfrac18\gamma\min(t,t^{-1}),
\end{equation}
this reverse assignment works, whereas \((E_3,K^{\pc})\) in the
forward order fails.
\end{corollary}
\begin{proof}
Write \(\mu=\min(t,t^{-1})\) and let \(C\) be the metric of a
polyconvex barycentre. Put \(D=h C^{-1}\), the cofactor metric.
The gradient and cofactor estimates used in
Section~\ref{sec:universal}, together with
\((u^\top Cu)(u^\top Du)\ge h\), give for any unit \(u\)
\begin{align*}
 |u^\top(C-I_3)u| &\ge |d|\min(1,h^{-1})\min_i u_i^2,\\
 |u^\top(D-h I_3)u| &\ge |d|\min(1,h)\min_i u_i^2 .
\end{align*}
For example at \(h>1\), \(u^\top Cu\ge h/(h-da)\) with \(a\)
the weighted average of \(u_i^2\). At \(h<1\) use the direct upper
bound on \(C\) and reciprocate for \(D\). Both matrices have spectra
between \(1\) and \(h\) in either order.

A first-grain \(E_3\) state fixes an inactive axis \(e_k\) in its
metric by \cite{P1}. For \(k=1,2\) the normalized tangent projection
\(w\) of \(e_k\) has \(|w-e_k|\le2\delta\) and squared orthogonal
component at most \(\delta^2\). Its metric value differs from one
by at most \(|d|\delta^2\). Each component of \(Rw\) has modulus at
least \(\gamma-3\delta\). For \(k=3\) compare squared tangential
areas, which by equality of Gram determinants must coincide. In
the first grain this is the cofactor metric on \(m\), within
\(|d|\delta^2\) of \(h\). Every component of \(Rm\) has modulus at
least \(\gamma-2\delta\). In both cases
\(\mu(\gamma-3\delta)>\delta\) contradicts the corresponding lower
bound. Theorem~\ref{thm:universal} forces a reverse match. Rotations
with no zero entry are dense, so closedness of the reverse incidence
set at \(m=e_3\) gives the first assertion.
\end{proof}

For \(R_0=\frac23\mathbf1\mathbf1^\top-I_3\) this gives the radius
\(\mu/24\) of Paper~1 and a reverse match on the corresponding ball
at each \(t\ne1\). On the axis itself the reverse order works along
the entire family of rotations \(R(s)\) given by scalar-first
quaternions \((9,-4,4,s)\), including exceptional values of \(s\).
The product of the nine entries of \((113+s^2)R(s)\) equals
\[
 4\cdot 8^4(81-s^2)^4(49+s^2)(256-81s^2).
\]
For \(t\ne1\) the reverse order is compulsory away from the four real zeros.
At \(s=\pm9,\pm16/9\) a zero in one of the first two columns also
gives a forward match. The corresponding right pure variant leaves
the associated tangent axis unstretched. A left twin between the
other tangent axis and \(e_3\) sweeps the required complementary
squared stretch between \(1\) and \(h\).

\subsection{An octahedron at needle extension}
The finite theorem already gives uniform coverage near \emph{both}
endpoints. For example one may take \(\varepsilon_0=1\) in
\(0<|t-1|<\varepsilon_0\), \(t_0=1\) in \(0<t<t_0\) and \(T_0=1\)
in \(t>T_0\). The either-order probability is identically one under
any orientation law. The limiting geometry gives a separate check
on the role of strain. We describe limits of compact sets of metrics
in Hausdorff distance. An individual match in a singular limiting
problem need not continue to a positive finite stretch.

\begin{proposition}\label{prop:needle}
As \(t\to\infty\), the limits of the full metrics \(C/h\) for
simple twins and four-leaf laminates, respectively, are
\begin{align*}
 \mathcal L_2&=\{bb^\top:\|b\|_1=1,\ b_1b_2b_3=0\},\\
 \mathcal L_4&=\{bb^\top:\|b\|_1=1\}\ \cup\
 \bigcup_{i=1}^3\{bb^\top:b\in\mathcal M_i\}\\
 &\hspace{12mm}{}\cup\{bb^\top:\|b\|_1\le1,\ b_1b_2b_3=0\},
\end{align*}
where \(\mathcal M_i\) consists of the vectors
\[
 (1-v)(1-2u)e_i-\sigma v(1-u)e_j+\tau vu e_\ell,\qquad
 0\le u,v\le1,\quad \sigma,\tau=\pm1 .
\]
In particular the complete tangential four-leaf limit for \(X\) is
\(\{zz^\top:z\in P_X\}\), with
\(P_X=\operatorname{conv}\{\pm v_1,\pm v_2,\pm v_3\}\).
Every ray from zero in the tangent plane gives a limiting
either-order match.
\end{proposition}
\begin{proof}
Since \(C/h=I_3/h+(d/h)(C-I_3)/d\), we can use the normalized
formula at the limit. On a simple edge it becomes the square of
\((1-v)e_i-\sigma ve_j\). Put \(w=uv\), and denote the latter
vector by \(b_1\) and its counterpart with \(\tau,\ell\) by \(b_2\).
For fixed \(v>0\) the first and second fillings become respectively
\[
 ((1-u)b_1+u b_2)^{\otimes2},\qquad
 ((1-u)b_1-u b_2)^{\otimes2}.
\]
Indeed \(H_1\to nn^\top\) uniformly, \(L\to\sigma(b_1+b_2)/2\)
and \(4d(1+h)v^2/D_2\to4\) for fixed positive \(v\). The first
family supplies the entire octahedron boundary up to overall sign.
For sequences with \(v\to0\), the latter scalar coefficient has
all cluster values in \([0,4]\), since \(D_2\ge d^2v^2\) for
\(h>1\). The additional limits of the second filling are multiples
of \(e_i e_i^\top\) between zero and one. They already occur at
\(v=0\) in the displayed description of \(\mathcal M_i\), realized
by letting \(v\to0\) with \(hv^2\to\infty\).
The two-well block divided by \(h\) becomes positive semidefinite
of determinant zero with trace plus twice the off-diagonal modulus
at most one. This gives the last set. Conversely, keeping the scaled
difference of diagonals and off-diagonal fixed at any strict limiting
point, the positive trace is determined by determinant \(1/h\) and
the inequality persists. Approximation gives the boundary as well.

All vectors exhibited have \(\ell^1\)-norm at most one. The image of
the octahedron boundary under \(X^\top\) equals the projection of
the solid, since every nonempty fiber has an endpoint on its boundary.
This proves the tangent formula. Moreover every boundary point of
\(P_X\) is the projection of an octahedron edge or vertex. Indeed
an exposed face projects from an exposed face, and even a triangular
face projecting onto a segment has its whole image covered by its
edges. Both \(P_X,P_Y\) contain the origin in their interiors.
On any ray take the nearer of their boundary points. It comes from
a simple edge in one grain and a filling in the other.
\end{proof}

\begin{figure}[tb]
\centering\includegraphics[width=\linewidth]{figures/needle.pdf}
\caption{Needle extension. Left, signed coordinate vertices and edges
project onto and inside a centrally symmetric polygon. Right, the projected hexagon for \([111]\) meets the diamond for \([001]\).
The filled dot on the ray is the first exit. The open dot is the
second exit. The opposite ray gives the same
rank-one tensor.}\label{fig:needle}
\end{figure}

\subsection{Compression and a nonuniform limit in the fractions}
At \(t\downarrow0\) the unscaled metric has a finite limit.
For fixed \(v>0\) substitute \(h=0\) in \eqref{eq:sheet}.
Now \(H_2\) extends continuously over the whole triangle. In the
first filling the scalar multiplying \(nn^\top\) in \(v^2H_1\)
tends to \(-(v^2-2v+2)\) at \(v>0\). At \(v\to0\) the possible
limits of this scalar lie in \([-2,0]\), since
\((dv-h)^2\ge(1-h)^2v^2\) for \(0<h<1\).
Thus one must include
\[
 I_3-e_i e_i^\top-\alpha nn^\top,\qquad 0\le\alpha\le1/2 .
\]
All occur by taking \(v\to0\) with \(v^2/h\to\infty\) and varying
\(u=w/v\). The two-well disk is obtained by setting \(h=0\) in
\eqref{eq:diamond} with semidefinite blocks, by the same trace
argument as above. These sequential upper and recovery statements
give convergence of the compact metric sets. The finite theorem
and compactness therefore imply coverage also for the limiting
compression problem. The stronger two-well assertion at exactly zero
from \cite{P1} does not imply its own uniform finite-strain lift.
Indeed \eqref{eq:ball} excludes \((E_3,E_3)\) for every \(t\ne1\).
Likewise the estimated limiting either-order two-well probability
\(0.84322\) under extension in \cite{P1} concerns a smaller budget.

\section{Four supporting gradients and four leaves}\label{sec:atoms}

How much can a bound on the number of supporting matrices tell us
about the number of splits needed to make a mixture? For two or
three pairwise rank-one-incompatible matrices, every homogeneous
gradient Young measure supported on the set is a Dirac mass
\cite{BJ87,Sv92}. For the three-matrix statement see in particular
Ball and James \cite[Example~5]{BJ15}. On a connected domain a
Lipschitz map whose gradient takes values almost everywhere in a set
of four pairwise rank-one-incompatible matrices is still affine
\cite{CK02}. Sequences of bounded gradients, however, can generate
a nontrivial measure on four such matrices
\cite{BJ15,BFJK94,Ta93}.

A classical \(T_4\) construction gives an infinite cyclic laminate.
At each turn of the cycle a fixed fraction of the remaining mass
splits off onto the atoms along rank-one segments. The residual mass
tends geometrically to zero. Iterating the convexity inequality and
taking the limit gives Jensen's inequality for every continuous
rank-one-convex integrand. Yet a finite binary tree on these atoms
would have a deepest nontrivial split and hence a rank-one pair.

Paper~1 \cite{P1} constructed such a measure in two tetragonal wells.
Its mean is attainable with three leaves. That paper also excluded
conventional \(T_4\) cycles visiting all three wells. Here we allow
an arbitrary four-point support. We first prove a necessary condition
for failure of finite splitting, then use the well geometry to rule
out that condition for supports visiting all three wells.

\begin{theorem}[Four-atom closure]\label{thm:atoms}
For the three tetragonal wells at every \(t>0\), \(t\ne1\),
\[
                    E_4=E_4^{\mathrm{lam}}.
\]
More precisely, every homogeneous gradient Young measure on four distinct
matrices in \(K\) visiting all three wells is itself a balanced four-leaf laminate,
with the original weights. For such a fixed support the pairing and
inner fractions are unique, and varying the outer fraction in \((0,1)\)
gives exactly the homogeneous gradient Young measures with that support.
On at most two wells the
assertion of equality concerns barycentres.
\end{theorem}

We use homogeneous gradient Young measures generated by uniformly bounded
gradients. Call a finite set of \(3\times3\) matrices \emph{planar} here if
there exist nonzero \(w,z\in\mathbb R^3\) such that
\[
              (X-Y)w=0,\qquad (X-Y)^\top z=0
              \qquad\text{for every pair }X,Y.
\]
Equivalently, after a translation and orthogonal changes of bases the
matrices vary only in a \(2\times2\) block.

A planar support can admit a finite tree. At \(t=2\) put
\(U=\diag(2,1,1)\) and
\[
 J_s=\tfrac35(-2,s,0)^\top(1,s,0),\quad s=\pm1,\qquad
 S=\tfrac1{205}\begin{pmatrix}187&-84&0\\84&187&0\\0&0&205\end{pmatrix}.
\]
Give \(U,U+J_+,SU,S(U+J_-)\) equal weights. These matrices are
distinct with a common third row and column. Indeed \(S\in\SO\),
\(\det(U+J_s)=2\) and \((U+J_s)^\top(U+J_s)=\diag(1,4,1)\), so
all four belong to \(K\). The first and last pairs are simple twins.
Their means differ by \((-126,-27,0)^\top e_2^\top/205\), so they
form a four-leaf tree.

\begin{proposition}[Reduction to a planar support]\label{prop:atomblock}
A homogeneous gradient Young measure on four distinct \(3\times3\)
matrices with nonplanar support is a finite binary laminate on its
four atoms.
\end{proposition}

\begin{proof}
Locally write \(X_i\) for the atomic matrices, \(\theta_i>0\) for their weights and
\(\mathcal V=\operatorname{span}\{X_i-X_j\}\). Put \(Z_{ij}=\operatorname{cof}(X_i-X_j)\),
using the convention \(M^\top\operatorname{cof}M=(\det M)I\).
Cofactors are quadratic, so the minor identities give
\begin{equation}\label{eq:atoms-global}
 \sum_{i<j}\theta_i\theta_j Z_{ij}
 =\sum_i\theta_i\operatorname{cof}X_i
       -\operatorname{cof}\Big(\sum_i\theta_i X_i\Big)=0 .
\end{equation}

\paragraph{A planar test.}
For rank-two \(P\in\mathbb R^{2\times3}\), \(Q\in\mathbb R^{3\times2}\),
the image under \(X\mapsto PXQ\) is a homogeneous gradient Young
measure. Indeed the pullback of a planar quasiconvex integrand is
quasiconvex. Complete the columns of \(Q\) to a basis and apply planar
quasiconvexity to the perturbation multiplied by \(P\) on each slice
with the third coordinate fixed, then integrate. The Jensen
characterization \cite{KP91} now gives the claim. Translation of the
support also preserves this property.

At any atom of the planar image the determinants of differences from
all other \emph{distinct} image points cannot all be strictly positive
if there is another point. Otherwise translating this atom to zero
gives a measure supported where \(\|M\|^2\le K_0\det M\) for some finite
\(K_0\), since only finitely many nonzero matrices occur. The projected homogeneous measure is compactly
supported and generated by bounded gradients, so in particular one
can take \(p=2>2K_0/(K_0+1)\), increasing \(K_0\) if needed. This violates
the planar quasiregular zero--one law of Astala and Faraco \cite{AF02},
which forces the mass at zero to be zero or one. A reflection excludes
strictly negative determinants as well. In particular a planar image
consisting of three points has a rank-one pair, since among three
nonzero edge determinants two have the same sign and meet at a vertex.
We can choose arbitrary nonzero \(p,q\in\mathbb R^3\) in the identity
\begin{equation}\label{eq:atoms-test}
         \det(PMQ)=p^\top(\operatorname{cof}M)q ,
\end{equation}
by taking the two rows of \(P\) and the two columns of \(Q\) to have
cross products \(p\) and \(q\), respectively.

\paragraph{Rank-one directions in the affine span.}
The rank-one elements of \(\mathcal V\) span \(\mathcal V\). To see this, let \(\ell\) be
a linear functional vanishing on those elements. For each \(\epsilon>0\),
compactness of the unit rank-one matrices gives
\[
 |\ell(M)|^2\le \epsilon |M|^2+
 C_\epsilon\operatorname{dist}(M,\mathcal V)^2
 \qquad(\operatorname{rank}M\le 1).
\]
Subtract the affine map with gradient \(\sum_i\theta_i X_i\) from a
generating sequence on a cube. After adjusting constants and taking a
subsequence, the resulting maps \(u_j\) converge uniformly to zero by
compactness and the zero weak gradient limit. For a fixed nonzero smooth
cutoff \(\psi\) supported inside the cube, extend \(\psi u_j\) by zero.
The gradients \(G_j=\nabla(\psi u_j)\) have bounded \(L^2\) norms, and
\(\operatorname{dist}(G_j,\mathcal V)\to0\) in \(L^2\) by generation and uniform
convergence. The real and imaginary parts of every Fourier coefficient
of \(G_j\) have rank at most one, with right factor the frequency.
Applying the estimate to these parts and summing by Parseval, first
letting \(j\to\infty\) and then \(\epsilon\downarrow0\), gives
\(\ell(G_j)\to0\) in \(L^2\). Thus \(\ell\) vanishes on every centred
atom, proving the assertion.

Since \(\dim \mathcal V\le3\), nonplanarity now forces a basis
\(a_k b_k^\top\), \(1\le k\le3\), with at least one of the two triples
of factors independent. Indeed, if both spans had dimension at most two,
their orthogonal complements would furnish \(z,w\). In particular the
four points are affinely independent. In the following linear algebra
we take the \(a_k\) independent. Interchanging the factors simply
interchanges the tests \(p,q\) in \eqref{eq:atoms-test} and transposes
\eqref{eq:atoms-global}. No invariance of gradient Young measures under
transposition is required.

\paragraph{Finding a rank-one pair.}
Assume to the contrary that \(Z_{ij}\ne0\) for all \(i\ne j\).
For \(M=\sum_k x_k a_kb_k^\top\) in \(\mathcal V\),
\[
 \operatorname{cof}M=\sum_{k<l}x_kx_l B_{kl},\qquad
 B_{kl}=(a_k\times a_l)(b_k\times b_l)^\top .
\]
Every nonzero linear functional on the span of the \(B_{kl}\) can be
evaluated by \eqref{eq:atoms-test}. Choose \(q\) avoiding the finitely
many orthogonality planes for their nonzero right factors, then solve
for \(p\) using independence of the left cross products.
By strict separation and the planar test, each vertex \(i\)
therefore satisfies
\[
                  0\in\operatorname{conv}\{Z_{ij}:j\ne i\}.
\]

Suppose first that no two \(b_k\) are parallel. We claim the span of
the six \(Z_{ij}\) has dimension three. Indeed a homogeneous quadratic
form on \(\mathcal V\) vanishing on the six differences vanishes on the basis
\(X_i-X_4\), \(i=1,2,3\), and on their pairwise differences. Polarization
makes the form identically zero. Apply this to every linear functional
on cofactors, using independence of the three \(B_{kl}\).

On the other hand, the four vertex relations give four nonnegative
rows of coefficients on the six edges. Row \(i\) has positive entries
on at least two edges incident to \(i\) and vanishes off its incident
edges. Together with the strictly positive row in
\eqref{eq:atoms-global}, these rows have rank at least four. Indeed,
in a dependence among the vertex rows, every row with nonzero
multiplier must meet at least two rows with multipliers of opposite
sign, to cancel each of its positive entries. This forces two positive
and two negative multipliers, and the supports are precisely the
incident edges of a common four-cycle. Cancellation on that connected
cycle determines all multipliers up to scale, giving row rank three.
The global row then adds a fourth dimension since it is positive on
the two omitted edges. Thus the six cofactors span at most two
dimensions, a contradiction.

If the \(b_k\) are all parallel, every nonzero difference has rank one.
Otherwise the only remaining case is \(b_1=b_2\) after relabelling
and rescaling, with \(b_3\) independent of \(b_1\). Write the
coordinates of the four points relative to any origin in their affine
span as \((y_i,s_i)\in\mathbb R^2\times\mathbb R\). In the basis
\(B_{13},B_{23}\), the cofactor \(Z_{ij}\) has coordinates
\((s_i-s_j)(y_i-y_j)\).
Thus the \(s_i\) are distinct and so are the \(y_i\). At both the
minimum and maximum of \(s_i\) the vertex relation places \(y_i\)
in the convex hull of the other three. Hence the planar convex hull
has at most two vertices, contrary to affine independence in three
dimensions. This proves the existence of a rank-one pair.

\paragraph{Merging the pair.}
Let \(X_1-X_2=a b^\top\) have rank one, and merge the two atoms at
their conditional mean \(Y\). The three resulting points \(Y,X_3,X_4\)
still satisfy the minor identities because minors are affine along
rank-one lines. At this stage we make no assumption that the merged
measure is generated by gradients.

If the three differences all have rank at least two, set
\(A=X_3-Y\), \(B=X_4-Y\). Equation~\eqref{eq:atoms-global} for the
merged measure reads
\[
   \alpha\operatorname{cof}A+\beta\operatorname{cof}B+
       \gamma\operatorname{cof}(A-B)=0,\qquad \alpha,\beta,\gamma>0 .
\]
Completing the square gives
\[
 (\alpha+\gamma)\operatorname{cof}
       \left(A-\frac{\gamma}{\alpha+\gamma}B\right)
 =-\left(\beta+\frac{\alpha\gamma}{\alpha+\gamma}\right)
       \operatorname{cof} B .
\]
The determinant of a \(3\times3\) cofactor is a square. Thus \(B\)
has rank two, and both matrices inside the cofactors have the same
left and right kernel lines, say \(\mathbb R z,\mathbb R w\). The three
differences share these lines and have cofactors proportional to
\(zw^\top\) with nonzero multipliers. Nonplanarity implies
\(z\cdot a\ne0\) or \(w\cdot b\ne0\). In the first case take
\((p,q)=(a,w)\) in \eqref{eq:atoms-test}, and in the second take
\((p,q)=(z,b)\). Either choice identifies \(X_1,X_2\) and gives
three nonzero difference determinants in the projected triangle.
This contradicts the planar test on the original measure.

Consequently the merged triple has a rank-one pair. Merge it with
its actual relative weights. For the final two points the cofactor
identity forces rank at most one for their difference. Reversing the
merges realizes the given measure by successive binary splittings.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:atoms}]
Suppose four distinct atoms visit all three wells. The geometric
observation of \cite{P1} excluding a conventional three-well \(T_4\)
also excludes any planar support here. Indeed \(Xw\) and \(X^\top z=u\)
would be fixed. For \(X=Q U_i\) the lengths \(|U_iw|\) and
\(|U_i^{-1}u|=|z|\) would then be independent of \(i\). Within each of
\(w,u\) all coordinates have equal nonzero modulus. In the well
visited twice, \(Q\) would have prescribed images on \(U_iw\) and
\(U_i^{-1}u\). These are independent since \(u\) cannot be proportional
to \(U_i^2w\). Their images determine a unique proper rotation, a
contradiction.

Proposition~\ref{prop:atomblock} therefore gives a binary tree.
An unbalanced tree would have a three-leaf child using two wells by
\cite{P1}, opposite a pure state from the remaining well. In the
child metric the inactive axis has eigenvalue one, while the active
block has determinant \(t^2\). Rank-one matching to the pure state
requires the metric difference to be singular, forcing an active
eigenvalue one and hence active trace \(1+t^2\). The resulting squared
norm \(2+t^2\) equals that of every leaf, contradicting strict convexity
of the squared norm at a nontrivial mean. This leaves only the balanced
tree.

The merging argument applies to \emph{any} rank-one pair in the
support, so its complementary pair must also be rank-one connected.
Two different pairings would give a cycle of four jumps
\(\sum_{i=1}^4 a_i b_i^\top=0\). The row spaces of the two factor
matrices \([a_i]\), \([b_i]\) are orthogonal in \(\mathbb R^4\).
Since the jumps span \(\mathcal V=\operatorname{span}\{X_i-X_j\}\),
nonplanarity makes one factor matrix have
rank three, leaving rank one for the other. This would give a rank-one
difference between the two distinct atoms in the repeated well,
impossible for proper rotations of the same stretch.

Write the uniquely paired children as \(X_1+fJ_1,X_3+gJ_2\), where
\(X_1,X_3\) are in the repeated well, \(J_1=X_2-X_1\) and
\(J_2=X_4-X_3\). The determinant of the difference of their metrics
is \(2(t^2-1)^3fg(f-g)/(1+t^2)\) by \cite{P1}. Thus \(f=g\) since
both are interior. Let \(J_3=X_1-X_3+f(J_1-J_2)\) be the outer jump.
The three jumps form a rank-one basis of \(\mathcal V\). Any other common
fraction \(f'\ne f\) would give the jump \(J_3+(f'-f)(J_1-J_2)\),
a combination with all coefficients nonzero. This matrix has rank
at least two, since in the rank-one factorization one triple is
independent and the other spans at least two dimensions. The outer
fraction is free once the children are fixed.

Finally, \cite{P1} places every barycentre using at most two
wells in a two-well hull realized with at most three leaves, and every
measure with at most three atoms uses at most two wells. The converse
inclusion follows by rank-one lamination.
\end{proof}

\begin{remark}[Which factor is independent?]
Return to the notation \(i,j,\ell,\sigma,\tau,n,L\) of
\eqref{eq:sheet}, with \(v\) the common inner fraction.
The two inner normals are \(e_i+\sigma e_j,e_i+\tau e_\ell\).
Their span contains \(n\) and excludes \(L\), so the fixed outer
normal \(n\) gives left and right factor dimensions \((3,2)\).
For the moving normal \(L\), write \(F\) for the first child and
\(M=I-nn^\top\). The second child has metric \(M F^\top F M\).
Reflecting on each side gives its compatible representative
\[
 H=\left(I-2\frac{(Fn)(Fn)^\top}{|Fn|^2}\right)FM
   =F+\frac{2dv}{|Fn|^2}(Fn)L^\top ,
\]
where the last equality follows by substituting the first twin metric.
In particular \(|Fn|^2=D_2/(1+h)\) recovers \(H_2\) in
\eqref{eq:sheet}. The action on \(L^\perp\) and positive orientation
fix \(H\) uniquely for this metric. The inner jumps have left
factors proportional to \(F(-e_i+\sigma e_j)\) and
\(H(-e_i+\tau e_\ell)\), by the simple-twin formula in \cite{P1}.
Together with \(Fn\) these span a plane, since the two vectors
inside parentheses differ by \(\sigma n\). This gives dimensions
\((2,3)\).
\end{remark}

The supplement checks the cofactor identities, the \(256\) vertex-row
support patterns and \(264\) rational four-leaf trees. The projection
argument above is independent of these computations.

\subsection{A common leaf budget at a triple junction}

At a triple line we must use one macroscopic gradient per grain on
both of its faces. The face jumps must satisfy the Hadamard condition
with a consistent choice of rotations around the line. We impose no
external load or prescribed macroscopic gradient.

\begin{corollary}[A homogeneous leaf bound]\label{cor:cap}
Fix \(t>0\), \(t\ne1\), and three distinct face-normal lines in
the plane perpendicular to the triple line. Give the three grains
independent Haar orientations. Let \(N\) be the smallest common
cap on the number of terminal leaves \emph{per grain} for which a
closed grain-homogeneous junction exists almost surely. Then
\[
                         5\le N\le9 .
\]
The upper bound works for every orientation. At the lower end, even
allowing arbitrary homogeneous gradient Young measures on at most
four atoms per grain gives probability zero.
\end{corollary}

\begin{proof}
For a cap of four leaves, the face metric equations alone fail almost
surely by the proof of \cite[Theorem~3.1]{P2}. These equations depend
only on barycentres, so Theorem~\ref{thm:atoms} gives the same
obstruction with four atoms per grain.

For the upper bound we follow Ball and Galanopoulou
\cite[Theorem~18]{BG} and count the leaves in their diagonal
construction. We use the planar step of \cite[Theorem~3.1]{P1}.
With planar stretches
\(\diag(s,1),\diag(1,s)\), a block of determinant \(s>0\) whose
metric satisfies \eqref{eq:diamond} with \(h=s^2\) costs at most
three leaves. On the boundary it is a simple twin up to rotation.
For an interior block the difference of its metric and a pure metric
is indefinite, since they are distinct and have the same positive
determinant. Rotate the pure block to agree with the given block
along an equal-stretch line. The resulting rank-one ray from the
pure block through the given block keeps the determinant fixed and
reaches the boundary of the compact admissible set. One pure leaf
and the two leaves of this boundary twin suffice.

Put \(r=t^{1/3}\). First construct
\[
 D_1=\diag(r,r^2,1),\qquad D_2=\diag(r,1,r^2).
\]
In each active plane the determinant is \(t\) and the slack in
\eqref{eq:diamond} is \(1+r^6-r^2-r^4=(r^2-1)^2(1+r^2)\).
Thus each \(D_i\) costs at most three leaves. In the last two
coordinates these matrices now provide the planar pair with
\(s=r^2\). The target \(rI_2\) has determinant \(r^2\) and slack
\(1+r^4-2r^2=(r^2-1)^2\). This second step again uses at most
three leaves. Extend its rotations by the identity on the first
axis, where the common stretch is \(r\). Substituting the rotated
trees for \(D_1,D_2\) at the outer leaves gives \(rI_3\in E_9^{\lam}\).

For a lab-to-crystal frame \(G_i\), left rotation gives the admissible
representative \(rG_i^\top\). The laboratory gradient in every grain
is then \(rG_i^\top G_i=rI_3\). All face jumps vanish and the
rotations close around the line.
\end{proof}

\section{The orientation quotient and quantitative local tests}\label{sec:cover}

Theorem~\ref{thm:universal} permits the winning order, sheet and
fractions to depend on the geometry. Over a measurement window one
might instead want to keep the order and a single sheet, or allow
only two sheets meeting along a specified edge. We give examples of
both kinds on a compact five-dimensional cover. A third question is
whether the fractions can be chosen smoothly. The examples show
why a change of sheet calls for a separate check.

\subsection{A compact cover and its multiplicity}
A signed permutation \(P\) acts on a crystal by \(F\mapsto PFP^\top\).
This preserves determinant, rank-one splittings and the set of variants
up to relabelling and signs. On tangent frames one can therefore use
independent signed permutations on the left, as well as a common
orthogonal change of basis on the right.

Let \(P,Q\) put \(m,Rm\) respectively in the same closed chamber of
decreasing nonnegative coordinates. Use the frame of \cite{P1}
\[
 [\,n(a,b)\ X(a,b)\,]=\frac1{1+a^2+b^2}
 \begin{pmatrix}
 1-a^2-b^2&-2a&-2b\\
 2a&1-a^2+b^2&-2ab\\
 2b&-2ab&1+a^2-b^2
 \end{pmatrix}.
\]
The chamber corresponds precisely to
\(\mathcal D=\{0\le b\le a,\ a^2+b^2+2a\le1\}\), since
\(a=n_2/(1+n_1)\) and \(b=n_3/(1+n_1)\).
Write \(Pm=n(a,b)\), \(QRm=n(c,e)\). The two tangent frames can be
taken to be \(X(a,b)\) and \(X(c,e)H\), where \(H\) is the matrix of
\(QRP^\top\) on the tangent planes. The determinant of \(H\) is
\(\delta=\det Q\det P\). Since negating a tangent frame preserves its
metric, one may represent \(H\) up to sign by
\[
 H(z,\delta)=\frac1{1+z^2}
 \begin{pmatrix}1-z^2&-2z\\2z&1-z^2\end{pmatrix}
 \diag(1,\delta),\qquad -1\le z\le1 .
\]
The angular range is a full half-turn. Exchange of grains transposes
\(H\), sending \(z\) to \(-\delta z\). Thus a compact cover for
either-order existence is
\[
 \overline{\mathcal F}_5=
 \{(a,b,c,e,z,\delta):(a,b),(c,e)\in\mathcal D,\ a\le c,\
                    |z|\le1,\ \delta=\pm1\}.
\]
Ordering the two pairs lexicographically is convenient for choosing a
representative. Its graph in the product of the two chambers is not
closed, since \(a<c\) may approach \(a=c\) with \(b>e\). We keep
both copies at ties. This construction includes axial normals, all
mirror walls and both ends of the spin chart.

For a generic interior representative, \(P,Q\) have \(48\cdot24\)
choices with prescribed determinant product. There are two spin signs
and two orders. For each such choice reconstruction is unique, since
\[
 QRP^\top=n(c,e)n(a,b)^\top
                  \ \pm\ X(c,e)H(z,\delta)X(a,b)^\top .
\]
Strict chamber inequalities make the sorting permutations unique at
each reconstructed orientation. Hence the generic physical multiplicity
is \(4{,}608\) on \(\mathbb S^2\times\mathrm{SO}(3)\). A count of
\(9{,}216\) applies to the doubled space with \(R\in O(3)\), on which
all \(48^2\) pairs are allowed. Simultaneous tangent reflection is
already a basis change. It supplies no additional independent factor.
A volume check gives the same answer. With unit sphere area \(4\pi\)
and a full twist of length \(2\pi\), the unnormalized physical volume
is \(32\pi^3\). Each chamber has area \(\pi/12\), ordering divides
the product by two up to null walls, and the two spin intervals each
have length \(\pi\). The quotient volume is \(\pi^3/144\).

\paragraph{Global certificate.}
Each parity is covered by the single closed box
\([0,1/2]^4\times[-1,1]\). The argument of
Theorem~\ref{thm:universal} applies to these whole boxes. No numerical
subdivision is required, and there is no unresolved orientation set at
any positive finite stretch. The Python and C\# verifiers in
\texttt{cover/} check the polynomial identities for the frames, the
edge and Gram determinants, the generic witness, the cleared identity
\eqref{eq:oppsigns}, and the nine possible local sign tables. For
example the C\# polynomial checks use tensor interpolation on integer
grids, with more points per variable than its separate degree. The
topological and compactness arguments are analytic. For the extension endpoint the octahedral argument in
Proposition~\ref{prop:needle} applies to both boxes. The following
interval checks address a separate, local question.

\subsection{Certificates with a restricted choice of branches}
Use \(g=(a,b,c,e,z)\), holding \(\delta=-1\) fixed in the examples.
Table~\ref{tab:localcover} gives closed coordinate boxes in the maximum
norm. The formulas continue outside the sorting chamber, so a box
centered on a wall is tested on both sides without sorting it again.

\begin{table}[tb]
\caption{Uniform local certificates. The last row gives two different
gluings on the same box. The decimal \(z_*=-0.22576329479473\) is exact.}
\label{tab:localcover}
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Center \(g\)& Radius & \(t\) & Test\\
\midrule
\((2/5,1/5,2/5,1/5,1/16)\) & \(10^{-6}\) & \(6/5\) & Two wells\\
\((0,0,2/5,1/5,-1/3)\) & \(10^{-4}\) & \(6/5,4/5,1.010926\) & Interior\\
\((3/8,0,3/8,0,z_*)\) & \(10^{-6}\) & \(6/5\) & Two seams\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{A scalar sign change.}
In the first row, use edge \(13\) with positive sign against the
two-well region on \(23\). Write
\([u\ v]=[w_2\ w_3]^{-1}[v_1\ v_3]\), \(L=\det[u,v]^2\),
\(p=x(1-x)\) and \(W=(1-x)uu^\top+xvv^\top-\rho p(u+v)^{\otimes2}\).
The active block of the second grain must be \(I_2+dW\). Its determinant
condition is \(\operatorname{tr}W-1+2\rho pL=0\), by the edge
determinant formula. This expression has opposite signs at
\(x=12/25,1/2\) throughout the box. On the intervening interval the
checks give \(|W_{12}|<|\rho|pL\) and \(2\rho^2 pL<1\). At a root
these are the strict diamond and positive trace tests of
\eqref{eq:diamond}. Together they give a simple twin against a two-well
state by the intermediate value theorem.

\paragraph{Interior fixed points.}
For the second row use the simple twin in the second grain.
At the center the sorted frames have rows
\[
 X=\begin{pmatrix}0&0\\1&0\\0&1\end{pmatrix},\qquad
 Y=\tfrac13\begin{pmatrix}-1&2\\2&-1\\-2&-2\end{pmatrix}.
\]
These represent the axial forbidden center of \cite{P1}, since cycling
the first crystal coordinates to \((3,1,2)\) and negating the third
coordinate of the second crystal produce exactly these frames from
\(m=e_3\) and \(R=\frac23\mathbf1\mathbf1^\top-I_3\). The decimal
stretch uses the rounded \(\mathrm{BaTiO}_3\) ratio of \cite{P1}
as an exact input.

Let \(r(f;g)\) be the three upper triangular entries of the normalized
metric difference, \(f=(x,v,w)\). Put \(B=g_0+[-s,s]^5\),
\(Z=f_0+[-b_0,b_0]^3\), and \(J=(D_f r(f_0;g_0))^{-1}\).
The Python verifier encloses
\[
 \begin{aligned}
 \mathcal K={}&-Jr(f_0;g_0)-J[D_g r(f_0;B)](B-g_0)\\
              &+(I_3-J[D_f r(Z;B)])(Z-f_0)
 \end{aligned}
\]
by exact rational interval differentiation. Square brackets denote
enclosures. Each of the three tests gives
\(\mathcal K\subset(-b_0,b_0)^3\) with \(b_0=1/100\), strictly inside
the physical prism after adding \(f_0\). Thus for each input the map
\(f\mapsto f-Jr(f;g)\) has a fixed point by Brouwer's theorem.
For each of the three stretches a fixed branch works throughout its
box. The indices and rational centers appear in \texttt{cover.json}
with axes numbered from zero.

In fact the verifier sums the absolute interval bounds in each row
of \(I_3-JD_f r\), multiplies by \(b_0\), and adds the nonnegative
center and input terms. The result is strictly less than \(b_0\).
Thus the map is a contraction in the maximum norm on \(Z\) for each
input. Its fixed point is unique within \(Z\), and \(D_f r\) there
is invertible. The implicit function theorem gives smooth local
dependence on the input on this interior branch.

\paragraph{Gluing through an edge.}
The last row uses a signed coordinate \(q\) transverse to the seam.
The center is \((x,y,q)=(3/4,3/4,0)\), of radius \(b_0=1/1000\).
For \(q\ge0\), take the physical coordinates to be
\((x,v,w)=(x,y,q)\) for the first gluing and
\((x,v,w)=(x,1-q,y)\) for the second. For \(q\le0\), first replace
\[
 (x,y,q)\longmapsto (x+\alpha q,y+\beta q,\gamma q),
 \qquad \gamma<0 ,
\]
using the rational shear in the certificate, and use a different
sheet. The shared signed edge makes the difference continuous at
\(q=0\). In both gluings the source and seam edges run from variant
\(3\) to variant \(1\) with negative sign. Here either ordering of the
two nonshared vertices in \eqref{eq:sheet} is allowed by relabelling.
The first chart crosses \(w=0\) (equivalently \(w=v\) after exchanging
the nonshared vertices), the second \(v=1\). Using \(J\) from the
positive chart, the same enclosure is strict on both half-boxes.
The line from the center to any point stays in its half-box, so the
piecewise derivative calculation suffices for the continuous fixed
point argument.

The seam actually occurs inside the tested spin interval. At the
central normal \((55,48,0)/73\), let \(T\) be the projected normalized
source metric at \(x=3/4\). The two edge metrics coincide when the
reflection \(H(z,-1)\) commutes with \(T\), equivalently
\((1-z^2)T_{12}+z(T_{22}-T_{11})=0\). The two spin endpoints give
opposite signs. For \(t=6/5\) the exact seam spin is the negative
root of
\[
                    115632z^2-486077z-115632=0 ,
\]
within \(10^{-14}\) of \(z_*\).

\paragraph{A change of slope at the seam.}
Fix that root and vary only \(a\) through \(3/8\) in the unsorted
box. Let \(r_+\) and \(r_-\) denote the smooth extensions of the
two residuals, including the prescribed shear on the negative side.
At the common zero \((x,y,q)=(3/4,3/4,0)\) both fraction Jacobians
are invertible. For either extension, Cramer's rule gives
\[
 q'=\frac{dq}{da}
   =-\frac{\det[r_x,r_y,r_a]}{\det[r_x,r_y,r_q]} .
\]
Substitution of the two pairs of sheets and the rational shears
gives, in each gluing,
\[
              q'_-<q'_+<0,\qquad 0<q'_+-q'_-<4\cdot10^{-8}.
\]
The supplement checks these strict inequalities in the quadratic
field of the spin. Thus the positive half supplies the local solution
for \(a<3/8\), and the negative half for \(a>3/8\). The two solutions
join continuously, but their signed coordinate \(q\) is not
differentiable at the join. This concerns the specified charts and
does not rule out a different smooth match.

\paragraph{A pure endpoint.}
One can also join two source edges incident to variant \(i\). Use
\eqref{eq:twin} with \((i,j,\sigma,x=q)\) for \(q\ge0\) and
\((i,k,\tau,x=-q)\) for \(q\le0\), reversing the fraction if needed.
Both give \(V_i\) at the seam. For a unit \(u\perp v_i\) the slopes
of the normalized metric in direction \(u\) on the positive and
negative sides are respectively
\[
        (1-\rho)(u^\top v_j)^2,\qquad -(1-\rho)(u^\top v_k)^2 .
\]
They have opposite signs if each of the other endpoints \(v_j,v_k\)
is linearly independent of \(v_i\). A common derivative cannot then
be expected. The two certified gluings above concern nonpure seams.
The generic proof excludes pure matches and treats exceptional
orientations by compactness.

An independent C\# implementation checks all the local tests using
outward multiples of \(10^{-24}\) with arbitrary-size integers.
For the fixed point tests it replaces the first line of \(\mathcal K\)
by a direct enclosure of \(-Jr(f_0;B)\), using interval cofactors for
the inverse. These enclosures certify a match for each input. They
require neither a common vector of fractions for the whole box nor
uniqueness among all possible branches.

\paragraph{Adaptive partition and scope of the checks.}
The file \texttt{partition.json} records a refinement of the two
root boxes for each benchmark. To keep a labelled local certificate
near its center, bisect a longest side while the current box contains
a designated center but is not yet contained in its certified window.
Pass a center on a splitting plane to just one child, keeping both
children closed. Leaves without a designated center retain the global
proof. The C\# verifier parses the exported tree independently,
reconstructs the exact midpoints and checks inclusion in every local
window claimed. The counts across both parities are
\[
\begin{array}{lrrr}
 \text{Stretch}&\text{Local cells}&\text{Analytic cells}&\text{Undecided}\\
 6/5&3&253&0\\
 4/5&1&65&0\\
 1.010926&1&65&0\\
 +\infty\ \text{(limit)}&0&2&0
\end{array}
\]
These are box counts before chamber clipping, with two seam tests
on one cell. They are neither Haar weights nor a claim that interval
tests alone close the domain. The global proof covers even the
local cells without the refinement.

\section{Exact tests at and near loss of rank}\label{sec:suite}

The degree argument proves existence without locating a root.
Here we exhibit real algebraic witnesses for representatives of
the conic, wedge, shared-vertex and collapsed cases, together with
selected perturbations. An independent signed-remainder calculation
tests the three-atom construction of Theorem~\ref{thm:rank23}.
For generic controls the parity table selects odd-degree sheets
before root isolation. The catalogue is finite. Coverage between its
entries follows from Theorem~\ref{thm:universal}.

\paragraph{Inputs.}
The file \texttt{strata/catalogue.py} constructs two integer matrices
\(L,W\) with three rows and two columns and positive integers \(g,k\)
such that
\[
 G=L^\top L/g=W^\top W/k>0.
\]
The orthonormal frames are \(LG^{-1/2}/\sqrt g\) and
\(WG^{-1/2}/\sqrt k\). We remove the common congruence and divide
each quadratic tensor by its own scale, so the arithmetic is rational.
For example, a segment opposite a triangle on an ellipse is given by
\[
 L=\begin{pmatrix}1&0\\-1&0\\0&1\end{pmatrix},\qquad
 W=\begin{pmatrix}
 -4272&-32305\\ -35997&8900\\31595&5772
 \end{pmatrix},\qquad g=1,\quad k=1156139009 .
\]
Here \(G=\diag(2,1)\). To identify the conic at rank two, compute
a nonzero symmetric annihilator \(H\) of the four edge differences
in these rational coordinates. The trace and determinant of the
corresponding \(S=G^{1/2}HG^{1/2}\) are \(\tr(HG)\) and
\(\det H\det G\), including when \(G\ne I_2\).

We use the eleven stretch ratios
\[
 \tfrac1{20},\ \tfrac15,\ \tfrac12,\ \tfrac7{10},\
 \tfrac{19}{20},\ \tfrac{21}{20},\ \tfrac65,\ \tfrac32,\ 2,\ 5,\ 20.
\]
At each ratio there are \(22\) rank-loss controls. They include the
three conic types, the two-ray case, a shared vertex at the saddle
spectrum, coincident triples, a single collapsed triangle and pairs
of collapsed triangles. For seven of these controls we also rotate
the second crystal on the left by the scalar-first quaternion
\((16(t+1),t-1,2(t-1),1-t)\), with normalization understood.
Its rotation angle is at most \(\sqrt6\,|t-1|/[8(t+1)]\) radians.
All seven perturbed inputs have rank three at every listed ratio.
Finally we include the forbidden center from \cite{P1} and the five
axial cases \(s=0,1,8,9,10\) of that paper. The \(s=9\) case also
has rank two. Thus the \(385\) orientation--strain tests consist of
\(11\) rank-one, \(242\) rank-two and \(132\) rank-three inputs.

\paragraph{Certificates.}
The verifier reads one witness per input from \texttt{witnesses.json}.
It checks \(99\) common vertices, \(77\) pairs of simple twins, \(22\)
boundary witnesses with a sextic, and \(187\) strictly interior
witnesses with an octic. Degrees refer to the squarefree polynomial
used in a certificate, without an irreducibility claim. The sextic
cases use \(w=0\) or \(w=v\) on a parabolic section, as is consistent
with Proposition~\ref{prop:parabolic}. This partition records the
chosen witnesses, not the minimum number of leaves or the number of
solutions.

For the sheet tests, the rational univariate representation of
\cite{P1} supplies a polynomial \(f\) in \(v\), a rational isolating
interval, and four polynomials \(A,B,C,D\) giving \(x=A/B\) and
\(w=C/D\). The independent verifier forms the three entries of the
difference in \eqref{eq:twin} and \eqref{eq:sheet}, clears the sheet
denominator and \(B^2D^2\), and checks zero remainder modulo \(f\).
It checks squarefreeness and isolates one real root by Sturm's rule.
At that root it checks nonvanishing of the denominators and all
fraction bounds. In detail, the sign of a polynomial \(a\) at the
isolated root is the variation drop of the signed remainder sequence
starting with \(f,(f'a)\bmod f\). This is the Sturm--Tarski formula
on an interval containing just one root. A zero remainder gives sign
zero, and a rational point interval is checked by substitution.
The two-twin tests use polynomial fractions in a common parameter
with the same remainder and sign checks.

A singular fibre can also be checked without elimination. For two
copies of the displayed \(L\), take common variant \(3\), children
toward \(1,2\), signs \(+1,-1\) and filling \(r=1\).
The projected outer normal vanishes since \(L^\top(e_1+e_2)=0\).
The entire closed triangle \(0\le w\le v\le1\) therefore matches
the simple twin on \(1,3\) of sign \(+1\) at fraction \(1-v\).
The verifier checks this polynomial identity at each ratio.

\paragraph{Independent check of the chord test.}
Among the \(253\) rank-deficient inputs, \(99\) have a common vertex.
For each of the other \(154\) the verifier locates a transverse chord
crossing at zero strain by rational arithmetic, orders the projected
determinants, and for \emph{each} simple sign counts one interior root
of \eqref{eq:crossq}. It tests positive trace and both inequalities
\(|M_{12}|\le|\rho|pD\) at that root directly by signed remainders.
This check uses neither the archived sheet witnesses nor the estimate
\eqref{eq:slack}.

\paragraph{Selecting a sheet without solving its octic.}
For each generic pair the proof gives a constructive test of odd
degree using only linear systems and rational comparisons. Solve
the six affine edge--triangle systems at zero, then the \(36\)
three-column systems of Lemma~\ref{lem:crossing}. Retain a contact
only for two interior fractions with \(pM=qN\) and strain in the
chosen segment. For each signed source start with its initial bit
and toggle the partner signatures containing the corresponding
contact sign. This gives all odd-degree choices whenever the target
has no edge contact. One can then isolate a root on a selected sheet.

Of the \(77\) prescribed perturbations above, \(33\) retain dependent
projected axes within the first grain. The other \(44\) pass the
generic tests, with \(237\) lateral events in total and no target
contacts. The selector finds \(72,84,96,108,120\) odd-degree
labelled prisms on \(33,1,5,1,4\) inputs respectively. The file
\texttt{degrees.json} records the events and signature bits.
A zero degree is inconclusive. The separate root certificates also
work on the exceptional inputs.

\clearpage
\section{A guide for materials researchers}\label{sec:guide}

A flat boundary can fit two stress-free mixtures even when a junction
of three such boundaries cannot fit them all at once. This section
explains the distinction without the preceding derivations. The
practical question is which features of a mixture the specimen is
free to change.

\paragraph{What has to match on a flat face?}
Imagine drawing two crossing lines on the boundary plane before
transformation. The two grains must predict the same lengths and
angle for those lines after transformation. When they do, a rigid
rotation brings the two deformed line pairs into coincidence.
This is what zero mismatch of the tangential metrics means.
The lines can still change length and angle relative to the parent
crystal. Even two identical transforming grains can match perfectly
while the specimen changes shape.

Take two differently oriented grains undergoing the same
cubic-to-tetragonal transformation. The axial stretch \(\eta_2\)
and the basal stretch \(\eta_1\) are measured relative to the
corresponding parent lengths. The ratio \(t=\eta_2/\eta_1\)
equals the product lattice ratio \(c/a\) when the parent reference
lengths are equal, as in the \BTO\ example in Paper~1 \cite{P1}.
The MnNi correspondence there gives \(\sqrt{2}\,c/a\) instead.
In either case the distinguished axis can follow any of three cubic
axes, giving three variants.

A simple twin alternates two compatible variants across parallel
twin planes. One way to build a more intricate pattern is to
alternate two colonies of simple twins sharing a variant. The
resulting binary tree has four leaves. Each leaf counts one occurrence
of a gradient in the construction. It need not represent a new variant
or a single stripe in an image. Other four-leaf trees can use just two
variants. We allow a volume fraction to vanish, so a colony may drop
out or a twin may reduce to a single variant.

For \emph{every} plane and relative orientation and every \(t>0\),
at least one assignment works. We can put the simple twin in grain~A
and the four-leaf construction in grain~B, or interchange their roles
(Theorem~\ref{thm:universal}). No special lattice alignment is needed.
This statement concerns the geometry of the averaged gradients.
It leaves out external loading, twin-wall energies, finite transition
layers and, in ferroelectrics, electrostatic costs. Compatibility
alone cannot predict which pattern will form or whether the specimen
will crack.

\begin{figure}[htb]
\centering\includegraphics[width=\linewidth]{figures/roles.pdf}
\caption{The left panel sorts Paper~1's small-strain Haar sample by
the grain that can carry a simple twin. On the right, grain~A must
present the same homogeneous state to both neighbors. The rotations
matching the three faces must also close around the line.}\label{fig:roles}
\end{figure}

\paragraph{What if one side must stay simple?}
In the small-strain limit, Paper~1 \cite{P1} tested \(1{,}048{,}576\)
orientation pairs drawn with rotation-invariant (Haar) weighting
(Figure~\ref{fig:roles}). Only grain~A could take the simple role
in \(416{,}218\) cases, only grain~B in \(416{,}838\), and either in
\(215{,}520\). Thus \(79.45\%\) of this sample worked in exactly one
direction. Averaging the two possible prescriptions gives a failure
estimate of \(39.72\%\). These percentages describe that limiting
sample. The frequency at finite strain can depend on \(t\).

There is also an exact directional result. If the normal is a cubic
axis of grain~A, putting the four-leaf construction in A always works,
for every relative rotation and positive stretch. For each \(t\ne1\)
there are open neighborhoods in which this assignment works and the
opposite one fails, even if A is allowed three atoms and B the full
polyconvex hull. Corollary~\ref{cor:axial} gives sufficient bounds
on both the normal and the relative rotation. The radius of the
joint neighborhood depends on \(t\) and the central rotation.

\newpage
\paragraph{Why three faces can fail together.}
At a triple line, a grain with one homogeneous average gradient must
use it on both incident faces. Even if the three matches can be made
separately, the required mixtures can disagree within a grain.
The rotations used to align neighboring grains must also return to
the starting orientation after a circuit of the line.

Paper~2 \cite{P2} tested \(32\) triple-line segments selected by hash
from the measured \texttt{Small IN100} network. It transferred two
sets of stretches, those of \BTO\ and \FePd, to the same geometries.
With at most four leaves per homogeneous grain, all \(64\) tests
failed already at the simultaneous face-metric equations. Tested
separately, all three faces had certified \emph{interior} matches on
at least \(26/32\) segments for \BTO\ and at least \(6/32\) for \FePd.
Every individual face admits a match if zero fractions are allowed,
by the present theorem.

Allowing arbitrary homogeneous gradient Young measures generated by
bounded gradients on at most four matrices per grain leaves the
possible averages unchanged (Theorem~\ref{thm:atoms}). For a fixed
nondegenerate junction at \(t\ne1\) with independent Haar grain
orientations, exact homogeneous closure almost surely needs more
than four leaves in \emph{at least one} grain. A larger homogeneous
tree is an option. With no imposed macroscopic deformation, at most
nine leaves per grain suffice to produce the same uniform dilation
in every grain. The smallest sufficient common cap for almost-sure
closure lies between five and nine (Corollary~\ref{cor:cap}).
These bounds count leaves per grain. They prescribe neither a
number of spatial sectors nor a level of residual stress.

\begin{table}[htb]
\caption{Which question can a boundary measurement answer? The first
three rows concern the three-variant tetragonal model.}\label{tab:guide}
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}>{\raggedright\arraybackslash}p{.68\linewidth}@{}}
\toprule
Setting & Interpretation\\
\midrule
Isolated flat face &
For every geometry and positive stretch ratio, at least one order
works. Either A carries the simple twin and B uses up to four leaves,
or the roles are reversed. Fractions may vanish.\\\addlinespace[4pt]
Prescribed simple side &
Some open sets fail at each \(t\ne1\). Averaging both prescriptions
gave \(39.72\%\) failures in Paper~1's small-strain Haar sample.\\\addlinespace[4pt]
Triple junction &
Check all faces with the same state per grain. For independent Haar
orientations, a fixed nondegenerate junction at \(t\ne1\) almost
surely rules out a common cap of four atoms.\\\addlinespace[4pt]
Angular uncertainty &
Ask whether a chosen order and branch work over the entire window.
Two sheets can also be joined at a common edge. Existence throughout
a window need not give smooth fractions.\\\addlinespace[4pt]
Finite-time image &
Variant counts alone cannot test a stress-free exclusion. Local
lattice strains and the three-dimensional face normal can help
interpret a pattern.\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Which conclusions survive measurement error?}
The angular uncertainty row of Table~\ref{tab:guide} raises three
questions. Can each possible geometry be matched? For an isolated
tetragonal face the answer is yes. Can the grains keep the same
roles and twin pattern throughout the window? Varying the fractions
within a pattern traces out a surface of metrics, called a sheet.
Interval bounds can certify a match on a chosen sheet, or on two
specified sheets that meet along an edge, for every input.

Do the fractions then vary smoothly? The interior examples in
Section~\ref{sec:cover} have smooth local solutions. In the two
examples where the solution changes sheet, the signed coordinate
crossing the edge is continuous but has different slopes on the two
sides.

\newpage
Paper~3 \cite{P3} tested \(30\) network facets with four transferred
stretch sets, \(20\) pairs of angular radii and eight directed tests,
including orthorhombic cases. Of \(19{,}200\) queries, \(3{,}351\)
gave uniform exclusion and \(2{,}002\) gave uniform existence. Another
\(125\) had both compatible and incompatible inputs in the same window.
The remaining \(13{,}722\) were unresolved. In the representative
subset of \(24\) facets with transferred \BTO\ stretches, eight
were certified strictly one-way for a \(0.25^\circ\) radius on the
\emph{relative} rotation and a \(1^\circ\) radius on the normal.
One assignment worked throughout the window and the other failed
throughout. This test did not require smooth continuation.

\paragraph{What can a micrograph show?}
Paper~3 compared two boundary planes at the same relative rotation
(cubic disorientation \(52.1691^\circ\)). One was strictly one-way,
the other two-way. Ten finite-time phase-field runs covered five
paired settings, including a grid refinement and longer continuations.
Starting from perturbed mixed states, both geometries developed and
retained all three resolved variants in each grain. A variant counted
as resolved when its local fraction exceeded \(0.75\) at no fewer
than \(1\%\) of the grain's sites in the region examined. Strained
variants can therefore appear even when an ideal stress-free match
in a prescribed direction is excluded. A useful experimental test
would combine three-dimensional boundary normals and variant fractions
with local measurements of residual elastic lattice strain.

\paragraph{Scope and reproducibility.}
The degree proof uses the three edges of the tetragonal triangle.
The general reduction for four supporting matrices in
Proposition~\ref{prop:atomblock} is independent of that construction.
Its application here uses the geometry of the three wells.
Extending the matching result to six-well orthorhombic alloys such
as Cu--Al--Ni or Ti--Ni--Cu B19, or to twelve-well monoclinic NiTi,
remains open in this work. The accompanying archive contains the
sources, exact witnesses and independent Python and C\# checks of
the local enclosures. The replay instructions are in the supplement.

\newpage
\paragraph{Preparation and provenance.}
Human contributor \texttt{123456} selected the finite-strain universality
and four-atom closure problems, requested separate mathematical and
materials tracks, and supervised the workflow. Gemini~4 Carbon performed
preliminary geometric and symbolic investigations, while GPT~6.3 Astra
(via Codex) developed the proofs, exact Python and C\# verification
programs (archived in
\texttt{martensite-\allowbreak four-\allowbreak leaf-\allowbreak universality-\allowbreak certificates.zip}) and
manuscript; both systems participated in multi-round cross-auditing and
editing. Empirical counts in this guide cite Companion Papers~1--3
\cite{P1,P2,P3} (evaluated on the public AFRL / DREAM.3D / MTEX dataset
\texttt{SmallIN100\_\allowbreak MeshStats.\allowbreak dream3d} with published lattice stretches),
whereas the mathematical replay here uses no external data. Prior to
personal human digestion and exposition (planned for Winter 2026--2027),
contributor \texttt{123456} claims no academic credit for these
AI-audited results, releasing them so researchers and AI agents can avoid
redundant token and compute expenditure on solved problems.

\end{document}